%% file: main.tex
\documentclass[11pt,reqno,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools}
\usepackage[letterpaper,textwidth=5.82in,textheight=8.83in,centering]{geometry}
\usepackage{microtype,needspace}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdfauthor={Rui Lv},pdftitle={Uniform Definability and Common Witnesses in Models of Determinacy}}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\ZF}{\mathsf{ZF}}
\newcommand{\ZFC}{\mathsf{ZFC}}
\newcommand{\AD}{\mathsf{AD}}
\newcommand{\DC}{\mathsf{DC}}
\newcommand{\R}{\mathbb R}
\newcommand{\HC}{\mathrm{HC}}
\newcommand{\HOD}{\mathrm{HOD}}
\newcommand{\WO}{\mathrm{WO}}
\newcommand{\PP}{\mathbb P}
\newcommand{\UU}{\mathbf U}
\DeclareMathOperator{\Det}{Det}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\tc}{tc}
\DeclareMathOperator{\Ord}{Ord}
\DeclareMathOperator{\dom}{dom}
\begin{document}
\begingroup\bibliofont\fontencoding{OT1}\selectfont\endgroup
\title[Common witnesses in models of determinacy]
{Uniform Definability and Common Witnesses\\ in Models of Determinacy}
\author{Rui Lv}
\address{College of Science, Xihua University}
\email{lvr@xhu.edu.cn}
\input{abstract}
\maketitle
\input{introduction}
\input{diagrams}
\input{choice}
\input{common}
\input{tests}
\input{selection}
\input{certificates}
\appendix
\input{names}
\clearpage
\section*{AI disclosure}
This work was developed overwhelmingly by GPT-6.3 Astra under the author's
direction and supervision.

\bibliographystyle{amsplain}
\bibliography{references}
\end{document}

%% file: abstract.tex
\begin{abstract}
We prove a uniform selection theorem for models of determinacy.
Assume that $V$ satisfies $\ZFC$ and has a proper class of Woodin
cardinals. We construct an inner model $U$ of $\ZFC$ that is
invariant under set forcing and contained in every transitive
class model of $\ZF+\DC+\AD$ containing all ordinals and definable
in $V$ from set parameters. For each parameter-free relation on
$U$ whose truth is the same in all these models, we obtain a
single parameter-free $\Sigma_2$ formula for selecting solutions.
Whenever an input in $U$ admits a common solution in $U$, this
formula uniquely defines the same solution in every model.
We also characterize when a fixed parameter-free $\Pi_1$ condition
admits a uniformly definable common witness, without assuming
agreement on arbitrary candidates. This holds precisely when the
models share a witness that is hereditarily countable in $V$.
\end{abstract}

%% file: introduction.tex
\section{The same witness in different models}

Assume that $V$ satisfies $\ZFC$ and has a proper class of
Woodin cardinals. Let $X$ range over the transitive class
models of $\ZF+\DC+\AD$ that contain all ordinals and are
definable in $V$ from set parameters. These parameters may
vary with $X$. We use the pure language of membership, with
no access to the parameters defining $X$.

Every such $X$ regards $\omega_1^V$ as uncountable. Yet no
parameter-free formula singles out the same uncountable ordinal
in every $X$ (Example~\ref{ex:ordinal}). More generally,
suppose that the models have a common witness to a given
condition. When can one formula pick out a witness uniquely
in each model and give the same set in all of them?

Our first result gives a sufficient condition for making
such a choice uniformly in an input. We construct a
parameter-free definable inner model $U$ of $\ZFC$ that is
unchanged by set forcing (Theorem~\ref{t:U}). For every $X$,
we have $U\subseteq\HOD^X$ and there is a real $r\in X$ such
that $U\subseteq L[r]\subseteq X$ (Proposition~\ref{p:aux}).
The real $r$ may depend on $X$. For a set hereditarily
countable in $V$, membership in $U$ is equivalent to membership
in every $X$ (Proposition~\ref{p:inter}).

Call a parameter-free formula $P(a,y)$ \emph{uniform on $U$}
if, for every $a,y\in U$, all the models $X$ agree on the
truth of $P(a,y)$. We write $P(a,y)$ for this common truth
value. The models may disagree on pairs outside $U\times U$.

\begin{mainthm}[Uniform selection]\label{t:main}
Suppose that $P(a,y)$ is uniform on $U$. There is a
parameter-free $\Sigma_2$ formula $F(a,y)$ in the language of
membership with the following property. For every $a\in U$
for which $P(a,y)$ has a solution in $U$, there is a solution
$f(a)\in U$ such that
\[
             \{y\in X:X\models F(a,y)\}=\{f(a)\}
                       \qquad\text{for every }X.
\]
The transitive closures satisfy
\[
             |\tc(\{f(a)\})|
             \leq \max\{\aleph_0,|\tc(\{a\})|\},
\]
where both cardinalities are computed in $U$.
\end{mainthm}

In the first display, $y$ ranges over all of $X$.
Even if $X$ has additional solutions outside $U$, none of them
satisfies $F(a,y)$ in $X$.
For example, let $P(a,y)$ say that $y$ is a pair consisting of
an ordinal and a bijection from that ordinal onto $a$. Choice
in $U$ supplies a solution, and all the models agree on the
bijection test for pairs in $U$. Thus one formula selects
the same ordinal and the same bijection in every $X$.

Conversely, any parameter-free formula that defines the same
total function on inputs from $U$ in every $X$ takes its values
in $U$ and satisfies the same size bound
(Proposition~\ref{p:converse}). When $P(a,y)$ has no solution
in $U$, Theorem~\ref{t:main} imposes no condition on $F$.
In general, one cannot require every model to report this
failure (Proposition~\ref{p:failure}).

\subsection{Common witnesses without a uniform test}
The models can have different first uncountable ordinals
(Example~\ref{ex:ordinal}). Since $U$ contains all ordinals,
the condition that an ordinal be uncountable is not uniform
on $U$. For a fixed sentence $\exists y\,R(y)$ with $R$ of
complexity $\Pi_1$, we give a criterion for the existence
of a uniformly definable witness. It requires no agreement
on the truth of $R$ for arbitrary candidates.

We take $y$ to encode the entire existential block. A
\emph{presentation} of a set $y$ is a real coding a well-founded
extensional relation on a subset of $\omega$ with a distinguished
root whose collapse is $y$. We require every node to be reachable
from the root by following the relation downward.

\begin{mainthm}[Common certificates]\label{t:summary}
Let $R(y)$ be a parameter-free $\Pi_1$ formula in the language
of membership. The following statements are equivalent.
\begin{enumerate}
\item There is a set $y$ that a single parameter-free formula
defines uniquely in every $X$. This set satisfies $R$ in
every $X$.
\item There is a set $y$ hereditarily countable in $V$ such
that $y\in X$ and $X\models R(y)$ for every $X$.
\item There is a set $y$ with a lightface $\Delta^1_3$
presentation such that $V\models R(y)$.
\end{enumerate}
\end{mainthm}

In (2), hereditary countability is measured in $V$. We do not
assume that the models share a presentation of $y$. To prove (3), we
first place $y$ in $U$ by Proposition~\ref{p:inter}. We use the diagrams
of \cite[Definition~3.1 and Theorem~3.2]{Spectra}. Each passing
diagram is a real recording truth values from which one can
recover a class model (Section~\ref{s:diagrams}). Among presentations
of elements of $U$ we seek one whose value satisfies $R$ in
all the models so obtained. Lemma~\ref{l:restr} gives a lightface $\Delta^1_3$
presentation with this property. Its value
may differ from $y$, but the formula $R$ stays fixed. Now
the presentation itself belongs to every $X$
(Lemma~\ref{l:bits}), so we can transfer the $\Pi_1$ assertion
to $V$ as in the proof of Theorem~\ref{t:cert}.

Theorem~\ref{t:cert} proves the equivalence for a wider class
of families, gives two further criteria inside common structures
and shows that the definition in (1) can be taken to be
$\Sigma_2$. Example~\ref{ex:local} separates existence in each
model from existence of a common witness. The uncountable
ordinal in Example~\ref{ex:ordinal} shows why (2) requires
hereditary countability in $V$.

\subsection{Uniformization and change of presentation}
To see how we select a value in Theorem~\ref{t:main}, first
consider a set $a$ hereditarily countable in $V$. Call a real
\emph{low in $w$} if its bits are lightface $\Delta^1_3(w)$.
We extend the Martin--Solovay test for reals in
\cite[Theorem~2.1]{Kord} to presentations of sets. We have
$a\in U$ exactly when there is a countable ordinal $\beta$
such that for \emph{every} real $w$ coding $\beta$, some
presentation of $a$ is low in $w$. The presentation may depend
on $w$. For arbitrary $a$ we apply this test in any set-forcing
extension making $a$ hereditarily countable. Section~\ref{s:common}
proves that the answer is independent of the extension, using
the potential class construction of \cite[Definition~2.6]{URL}.

By the classical uniformization theorem
\cite[Theorem~6C.5]{Mos}, every $\Pi^1_3$ relation on reals
has a $\Pi^1_3$ subrelation selecting one output for each input
with a nonempty section. Such a choice can depend on the presentation.
Suppose, for example, that both $0$ and $1$ are allowed outputs
and that we choose the parity of the root label. The one-node presentations of
$\varnothing$ with roots labeled $0$ and $1$ then give different
answers.

Burgess and Miller \cite[Section~1]{BM} consider invariant
uniformization over products of equivalence relations.
Kechris and Wolman \cite[Section~1.6 and Remark~1.19]{KWol}
distinguish selecting an output class from choosing a
representative by a function. For Borel equivalence relations,
\cite[Theorem~1.5]{KWol} characterizes smoothness by invariant
Borel uniformization properties under restrictions on the
sections. In our problem both variables range over presentations
of elements of $U$ hereditarily countable in $V$. Two
presentations are equivalent if they have the same collapse
value. A relation is invariant if replacing either presentation
by an equivalent one preserves its truth.

For any invariant $\Pi^1_3$ relation on this domain,
Theorem~\ref{t:low} selects one output value for each input
value that admits a solution. The theorem imposes no bound on
the number of solutions.
All presentations of the resulting graph form a $\Pi^1_3$
subrelation.

We adapt the names for subsets of ordinals in
\cite[Definition~6.3]{Common} to name arbitrary values in this
domain. A first uniformization chooses a name for a solution
from each presentation of the input $a$. As we vary the
enumeration of the transitive closure of $\{a\}$, the chosen
name may change. The names are indexed by countable ordinals. The category argument
in Section~\ref{s:choice} shows that some name occurs on a
nonmeager set of enumerations. The least ordinal indexing such a name fixes the output value.
A second uniformization gives a presentation of that value
low in the given presentation of $a$.

How does a uniform formula $P$ give such a relation on
presentations? We first prove that every $X$ contains $U$
(Proposition~\ref{p:aux}). The proof records the outcomes of
games on codes of ordinals. The two players have disjoint
payoff sets, which need not exhaust all plays. A single play in neither payoff set justifies a third label. The
record stores the label alone. In particular, every
model obtained from a passing diagram contains the inputs.
Reading the common answer to $P$ from these diagrams gives an
invariant $\Pi^1_3$ test on presentations (Lemma~\ref{l:upper}).

The function selected on hereditarily countable sets has a
strongly definable graph, domain and codomain and remains a
function in every set-forcing extension. Comparing two choices
in a common extension, as in Ulrich, Rast and Laskowski
\cite[Proposition~2.14(1)]{URL}, gives a well-defined value at
arbitrary ranks (Lemma~\ref{l:persistent}).

It remains to show how each $X$ can identify this value
even if it has other solutions. Fix an input with a solution
in $U$ and force the input to be hereditarily countable. In
the ambient extension the two payoff sets for each bit of the
output code are complementary. For this input we obtain in $U$
one forcing name for the strategies, the output code and its
collapse. Every $X$ can verify the same name. Conversely, a name gives the selected value if it passes the
test in even one $X$
(Lemma~\ref{l:recover}).

\subsection{Tests on the common domain}
For the models considered here, \cite[Theorem~4.1]{Spectra}
identifies the uniformly definable reals with the lightface
$\Delta^1_3$ reals. Its hypotheses hold because a passing
diagram exists (Lemma~\ref{l:supply}) and every $X$ satisfies
$\AD$.

There are two ways to impose hereditary countability on a
common set. For the families in Section~\ref{s:cert},
\cite[Theorem~A]{Common} identifies the intersection of the
classes $\HC^X$ with the level $W_\theta$ of a single hierarchy,
where $\theta$ is the least $\omega_1^X$ in the family.
At heights $\theta<\omega_1^V$ realized as some $\omega_1^X$,
\cite[Proposition~7.3]{Common} interprets invariant $\Pi^1_3$
tests on presentations inside $W_\theta$. If instead we measure
hereditary countability in $V$, the common sets so obtained
form $U\cap\HC^V$ (Proposition~\ref{p:inter}). We identify
this class with the union of all countable stages of the
hierarchy and prove that it is elementary in $U$
(Theorem~\ref{t:U}).

A related forcing-invariant construction appears in
Batzoglou \cite[Theorem~24.1]{Batzoglou}. Starting from a
Vop\v{e}nka cardinal, Batzoglou constructs a model $W$. The
parameter-free case takes the intersection of the classes
$\HOD$ computed inside the canonical models of $W$ and its
set-forcing extensions. The intersection is unchanged when recomputed after set
forcing. Its rank segment of height $\omega_1^W$ is elementary
in the full intersection.
Here the test on codes of ordinals defines $U$ before we
consider which models $X$ contain it.

Which tests on presentations arise from uniform relations
on $U$? In each finite arity, Theorem~\ref{t:tests} gives a
bijection between these relations and the invariant tests
for which both answers have $\Sigma^1_3$ definitions on the
presentation domain. If we allow one existential quantifier
over $U$ in front of a uniform relation, the corresponding
tests are exactly the invariant $\Pi^1_3$ tests. In both cases
the answers on presentations determine the relation at every
rank.

Expand $U$ by a predicate for each uniform relation. The sets
with lightface $\Delta^1_3$ presentations form the least
$\Sigma_1$-elementary substructure of this expansion
(Corollary~\ref{c:K}). The intersection in
\cite[Theorem~4.2]{CMSS} concerns $\Sigma^1_3$-elementary
substructures of the reals.

Hraboczki \cite[Definition~1.1 and Theorem~A]{Hraboczki} takes
a strictly increasing $\omega$-sequence $s$ of ${<}\lambda$-strongly
compact cardinals with supremum $\lambda$. The subsets of
$\lambda$ in the least transitive $\Sigma_1$-elementary substructure
of $H_{\lambda^+}$ containing every element of
$\Gamma_0=V_\lambda\cup\{s\}$ are precisely those uniquely
$\Sigma_1$-definable in $V$ from finitely many parameters in
$\Gamma_0$. In Corollary~\ref{c:K} each formula uses only
finitely many of the added predicates.

The elements of our least substructure also answer a question
about individual sets. Given a set $y$, when does one
parameter-free formula define $y$ uniquely in every $X$?
By Corollary~\ref{c:names} in Appendix~\ref{s:appendix},
this happens exactly when $y$ has a lightface $\Delta^1_3$
presentation. Here we prescribe the set itself. In Theorem~\ref{t:summary}
we prescribe only the condition that the witness must satisfy.

%% file: diagrams.tex
\section{Diagrams and definitions of reals}\label{s:diagrams}

We use reals in two ways. A diagram gives
answers about a proper class. A presentation gives the members of
a single set, their members, and so on. We first explain how to
ask a diagram a question about a presented set, even when the
presentation does not belong to the class.

\subsection{Universes and presentations}
Throughout the paper $V$ satisfies $\ZFC$ and has a proper class
of Woodin cardinals. Put $\Omega=\omega_1^V$ and
$T_D=\ZF+\DC+\AD$. By a \emph{model} $X$ we mean a transitive
proper class containing all ordinals, definable in $V$ with a set
parameter, and satisfying $T_D$. Write $\theta_X=\omega_1^X$.
For other transitive classes we state separately which axioms
are required. Truth in a class means relativization of each fixed
standard formula. The parameter defining $X$ is not available
to formulas evaluated in $X$.

Assertions about all models can be read schematically, one class
definition at a time. For agreement, one may first specify the
answer in one model and require that answer in each other model.
For a family with a minimum height we specify a member attaining it
and impose the lower bound on the other members. Intersections of
classes are read element by element. Quantifying over all definitions
at once would instead require an ambient satisfaction predicate
and separation for that predicate.

Write $\R=2^\omega$, coding sequences of integers by their graphs,
and write $z\oplus t$ for the interleaving of two reals. Pointclasses
are lightface unless in boldface; we show any additional real
parameters. Write $\WO$ for codes of well-orders on subsets of
$\omega$, including the empty order, and $\WO_\beta$ for the codes
of type $\beta$. Put $|w|=\beta$ for $w\in\WO_\beta$.

For a set $a$ put $S_a=\tc(\{a\})$, including $a$ itself.
A \emph{presentation} $v$ codes a well-founded extensional relation
on a subset of $\omega$ with a root from
which every node is reachable by a finite path following the
relation downward. Its value $[v]$ is the
collapse of the root. Thus $a$ has a presentation just when it
belongs to $\HC$, i.e., $S_a$ is at most countable. Validity is
$\Pi^1_1$. On valid inputs, equality of values can be witnessed by
a rooted isomorphism. To change the root keep only nodes reachable
from the new root. Codes of tuples use ordinary set-theoretic pairs.

We will sometimes join several presentations, adding new nodes
above old ones. In the resulting well-founded relation, possibly
with repetitions, put a mark on a pair of nodes just when their
values agree. This matrix is determined by the arithmetic rule that
each predecessor on either side must match a predecessor on the
other. Existence follows by collapse and uniqueness by induction
on ranks. Thus either answer to a comparison has an analytic
certificate. Take the quotient by equality of values and label each class by
its least integer. In the quotient, keep the nodes reachable from
the class of the designated root. These conventions
also apply to a coded sequence of presentations.

In particular, on valid inputs we can form a tuple code by
this construction and read its components by changing roots.
All intermediate records can be chosen uniquely by fixing the
integer numbering and the unused bits. Thus substitution into
a $\Pi^1_3$ test preserves that complexity: require the test
for every correct record. Use existence instead for a
$\Sigma^1_3$ test. We require validity separately when defining
a domain; in a statement restricted to valid codes no answer
on other reals is prescribed.

\subsection{Truth tables on finite sets of indices}
We use the diagrams of \cite[Definition~3.1]{Spectra}, also
described in \cite[Definition~2.1]{Common}. We recall the
decoding argument of \cite[Theorem~3.2]{Spectra} to make
the absoluteness between classes explicit. Let $T$ be a computably
enumerable theory extending $\ZF+\DC$. A real $b$ gives, for
each $n<\omega$, a table of truth values for all formulas with
assignments from
\[
       c_i\quad(i<n),\qquad u_{s,m}\quad(s\subseteq n,\ m<\omega).
\]
Their supports are $\{i\}$ and $s$, respectively. Increasing
injections act on the indices and supports, leaving $m$ unchanged.

\begin{definition}\label{d:good}
Write $G_T(b)$ if the following requirements hold.
\begin{enumerate}
\item The tables respect equality, substitution, the Boolean
clauses and the axioms of $T$. An existential answer is positive
exactly when there is a witnessing address in the same table.
Increasing injections preserve every answer.
\item The $c_i$ are strictly increasing ordinals. If $i$ follows
the entire support of $u$, then $\rank(u)<c_i$. Whenever
$\rank(u)<c_i$, moving the support positions strictly after $i$
to any increasing tuple above $i$ leaves $u$ unchanged modulo
equality. Check this equality in a single table whose indices include $i$
and all positions in the original and moved supports.
\item On every well-order on a subset of $\omega$, there is no
infinite descending membership sequence of addresses. To compare
addresses, move the union of their supports in order to a finite
ordinal and read its table.
\end{enumerate}
\end{definition}

The movement rule uses the rank inequality even when the support
extends beyond $i$. The test is $\Pi^1_2$: the first two clauses
are arithmetic, and a proposed descent on a linear order must
fail or the order must itself admit a descent.

\begin{lemma}\label{l:decode}
A passing diagram interprets a transitive class $Y_b$ containing
all ordinals and satisfying $T$. It has the table answers for all
standard formulas. For the same $b$, passage and interpretation
are absolute between transitive class models of $\ZF+\DC$ with
all ordinals. In particular they are unchanged by set forcing.
\end{lemma}
\begin{proof}
Use addresses supported on the ordinals and quotient by table
equality. Below $c_i$ in rank it suffices to use supports in
$i+\omega$, by the movement rule. This set of representatives
is closed under predecessors modulo equality, since membership
decreases rank. It is extensional: any distinction between two
sets has a witnessing member by the existential clause. A descent
would use only countably many indices and violate clause (3).
The addresses are well-orderable, so failure of well-foundedness
would give such a descent even without choice.

Collapse these set relations. The collapses agree where both are
defined, by recursion on predecessors, and every address occurs
below some $c_i$. Induction on formulas now gives the table answers in the union. A
positive existential answer supplies a witness in the same table.
Conversely, given a witness in the union, use a joint table for
the witness and the parameters and restrict the answer back to the
original table. In particular the collapsed $c_i$ form a strictly
increasing class of ordinals, so the transitive union contains
every ordinal. This construction is uniform in $b$.
Shoenfield absoluteness \cite[Theorem~8F.10(i)]{Mos} applies to
the test since the classes contain all ordinals. At each fixed
$i$ the addresses, comparisons and unique collapse are then the
same. The same argument works in an outer universe.
\end{proof}

We first describe what can be read from a given diagram, then
give a formula for the existence of a diagram inside a model.
\begin{enumerate}
\item For $G_{T_D}(b)$ the ordinal $\theta_b=\omega_1^{Y_b}$
has an empty-support address, so $\theta_b<c_0$ in the collapse.
Supports in $\omega$ suffice to list its predecessors, all reals
of $Y_b$, and all of $\HC^{Y_b}$. The lists of real bits and
the copy of $\theta_b$ are arithmetic in $b$: take least integer
representatives and consult the formulas for membership of each
numeral. In particular $\theta_b<\Omega$.
\item For passing $b$, the assertion that $Y_b$ contains $[v]$
and affirms a specified formula there is $\Sigma^1_2$ in $b,v$.
Supply a well-order of type $\rho$ and use supports in
$\rho+\omega$ below $c_\rho$ in rank. Keep the least integer
representative of each table equality class. Require a rooted
isomorphism onto a predecessor-closed subset of this quotient.
By closure, the image of the root collapses to $[v]$. Read the
formula at that address in the table. Apart from
well-foundedness all checks are arithmetic. If $[v]\in Y_b$,
one can take $\rho>\rank([v])$, since $c_\rho\geq\rho$.
This works for tuples and for a negative answer as well.
The answer is about the entire class, not its rank segment.
\item In a model $X$, for fixed $\varphi$ the assertion
\begin{equation}\label{eq:table}
 \exists b\,[G_T(b)\ \land\ \vec a\in Y_b^{\,k}
                      \ \land\ Y_b\models\varphi(\vec a)]
\end{equation}
has a pure $\Sigma_2$ expression. Supply $\omega$, its arithmetic
and the set of all its subsets. Check the least nonzero limit
ordinal and the recursion equations by bounded quantifiers; one
universal block rules out an omitted subset. All real and number
quantifiers in the test are now bounded. Supply also an ordinal
$i$, the succession sequence to $i+\omega$, the finite strings
of indices, the addresses and the collapse below $c_i$. Check
the string formats, the empty string and closure under appending
each letter. Check both directions of the address construction
from strings and integers. Finite order comparisons, formula
codes and table lookups use these records. Equal images must
correspond exactly to table equality, and the members of each
image must be exactly the images of its table predecessors.
Finally check the addresses for $\vec a$ and the answer bit.
All these checks are bounded in the supplied sets. Conversely
the preceding construction gives the required records in $X$
for $i$ sufficiently large. No bound by $\theta_X$ is imposed.
\end{enumerate}

\subsection{Supply and persistence}
We use the following two consequences of the large cardinal
hypothesis. First, $L(\R)\models\AD$ by
\cite[Theorem~8.24]{Neeman}: take an increasing $\omega$-sequence
of Woodin cardinals with a measurable above it. Measurables are
unbounded below a Woodin cardinal, by taking strongness points
above any prescribed bound and deriving measures. Applying
\cite[Theorem~2.6]{KW} in $L(\R)$ gives $\DC$ there. In particular
projective determinacy holds in $V$, since plays and strategies
are coded by reals.

Second, in every set-generic extension the large cardinal
hypothesis still holds, and truth in $L(\R)$ with old real
parameters is unchanged. Each Woodin cardinal above the size of the forcing poset remains
Woodin in the extension \cite[Corollary]{HW}.
For absoluteness use Woodin's theorem
\cite[Theorem~7.22]{Steel}, also \cite[Corollary~3.1.16]{Larson}:
take a limit of Woodin cardinals above the rank and size of the
forcing and a measurable above that limit. The embedding in a
further extension fixes the old reals; the two classes being
compared use their respective real sets before the further
collapse. We apply this to fixed formulas, in particular to
statements of second-order arithmetic.

The construction with one prescribed real is that of
\cite[Lemma~3.4 and Proposition~3.5]{Spectra}. For the club of
heights we use the argument of \cite[Lemma~8.2]{Common} with
$B=V_\kappa^{L(\R)}$. To match the height of a given model
we will prescribe countably many reals at once.

\begin{lemma}\label{l:supply}
Every real belongs to some $Y_b$ with $G_{T_D}(b)$. The heights
$\theta_b$ include a club in $\Omega$. Every model $X$ of height
below $\Omega$ has the height of some such diagram.
\end{lemma}
\begin{proof}
Fix a measurable $\kappa$ and take $B=V_\kappa^X$.
It satisfies $T_D$. For replacement use satisfaction for the set
$B$ in $X$ and bound the ranks of the values by inaccessibility
in $V$. Separation follows in $X$ as well. Sequences needed for
$\DC$ have bounded rank, and $B$ has all the reals and sets of
reals of $X$.

In $V$ add witness functions for the pure formulas of $B$ and
constants for any specified countable set of its reals. A normal
measure on $\kappa$ gives a common homogeneous set for the truth
values of all expanded formulas on increasing tuples of ordinals
below $\kappa$. Indeed, for a coloring of tuples, decide the color
on a measure-one set of last coordinates for each prefix. Intersect
for all prefixes bounded by a given ordinal, take the diagonal
intersection, and homogenize the induced prefix coloring by
induction. Intersect the sets for the different formulas.

For each arity enumerate the terms in the countable language,
allowing unused variables. Interpret $u_{s,m}$ by the $m$th
term on the tuple indexed by $s$, and retain the pure formula
answers. The witness functions give the existential clause
without increasing the support. A term has rank below a sufficiently late
indiscernible, hence below every indiscernible after its support.
For the movement rule, fix the tuple through $i$ and take $\kappa$
successive disjoint later tuples. If the value has rank below
$c_i$, two of these values agree since $|V_{c_i}|<\kappa$ in $V$.
Homogeneity gives agreement for every pair of separated tuples;
compare overlapping tuples to a third, later one. Every countable well-order embeds in the homogeneous set, so
clause (3) holds. This argument also constructs diagrams for
other theories from a set model of height $\kappa$ with the
same rank bounds.

Each real of the interpretation has the bits of an actual term
value in $B$, by the numeral tests. Named reals occur unchanged.
For $\theta_X<\Omega$ name a code in $X$ for every ordinal below
$\theta_X$. This gives equality of heights, since all interpreted
reals belong to $X$ and well-order types are absolute.
For the remaining assertions take $X=L(\R)$, naming any desired
real. For the club assertion homogenize at once with constants
for codes $r_\xi$ of all $\xi<\Omega$; there are still fewer
than $\kappa$ formulas. Keep the same pure witness functions and
at stage $\alpha<\Omega$ retain just $r_\xi$ for $\xi<\alpha$.
The resulting sets of reals increase and take unions at limits
since terms use finitely many constants. The heights are therefore
continuous at nonzero limits and are at least $\alpha$ at stage
$\alpha$. The limit closure points of this height function give
the club.
\end{proof}

\subsection{Reading one bit}
Put $D(t)=\Delta^1_3(t)\cap\R$, where complexity refers to the
set of positions carrying a $1$. Put $D=D(\varnothing)$.
We adapt the comparison game in the proof of
\cite[Theorem~4.1]{Spectra}. See also \cite[Exercise~6E.8]{Mos}.
We give the rank version since we also need to compare two
assertions that may both hold.

Write two $\Pi^1_3$ tests $A_i(t)$ as
$\forall u_i\, R_i(t,u_i)$, with $R_i$ in $\Sigma^1_2$.
Write $R_i$ as existence of a real giving a well-founded tree
on the integers, and let $d_i$ be the least possible root rank,
or $\infty$ if there is no such tree. Player $0$ writes $u_1$
and player $1$ writes $u_0$, alternating integers, $0$ first.
Order $\infty$ above every ordinal. The smaller rank wins,
with ordinal ties going to a designated player. If both ranks
are $\infty$, neither player receives the award.

Both awards are $\Sigma^1_2$. Exhibit a well-founded tree for the proposed winner. Consider maps
from any competing tree into this tree that preserve proper
extensions. For a strict comparison the map must send the root to
a proper descendant of the target root. For a weak comparison it
must send root to root. Forbid the strict comparison when the
proposed winner wins ties. Forbid the weak comparison when the competitor wins
ties. Such a map implies the rank comparison; conversely choose
successive images of children of sufficient rank, allowing
repetitions. An ill-founded tree cannot so map into a well-founded
one. The maps and competing witnesses are real challenges.

\begin{lemma}\label{l:bits}
Suppose exactly one of $A_0(t),A_1(t)$ holds in $V$. In any
transitive all-ordinal class containing $t$ and satisfying
$\ZF+\DC+\Det(\boldsymbol\Delta^1_2)$, exactly the true side
has a strategy avoiding the opposite award. In particular such
a class contains $D(t)$ pointwise.
\end{lemma}
\begin{proof}
In $V$ the true side wins by playing a fixed counterexample to
the false test. The counterexample need not be in the class.
The awards partition all plays in $V$, hence also in the class
by Shoenfield absoluteness \cite[Theorem~8F.10(i)]{Mos}
applied to each play there. Thus each award
is internally $\Delta^1_2$ in the parameters, and determinacy in
the class gives a winning strategy. Avoidance of the opposite
award is $\Pi^1_2$ in the strategy and parameters, so it persists
in $V$. If the strategy were for the false side, playing it against the
fixed counterexample would give incompatible awards. Apply
this argument at each integer to a complementary pair defining
the bits and use separation in the class.
\end{proof}

For later use enumerate all pairs of $\Pi^1_3$ tests with inputs
$(n,t)$ by $p\in\omega$. Let $L_i(p,n,t)$ require $A_i$ and the
nonexistence of a strategy for the opponent avoiding award $i$.
These $\Pi^1_3$ tests are disjoint: if at least one $A_i$ holds
the awards are complementary and determinacy applies. They
preserve every complementary pair. Consequently
\[
          C_p(t,r)\quad\Longleftrightarrow\quad
               \forall n\, L_{r(n)}(p,n,t)
\]
is a partial single-valued $\Pi^1_3$ relation whose outputs as $p$
varies exhaust $D(t)$. Indeed, for a total bit assignment each
polarity has a $\Pi^1_3$ definition. These conclusions hold also
within each model, with its own interpretations of the formulas.

%% file: choice.tex
\section{Selecting a value rather than a code}\label{s:choice}

The selection argument in this section needs only
$\ZFC+\Det(\boldsymbol\Sigma^1_2)$ in the ambient universe.
There are no class models in its hypotheses. Define
\begin{equation}\label{eq:N}
 \mathcal N=\{a\in\HC:\exists\beta<\Omega\
   \forall w\in\WO_\beta\ \exists u\in D(w)\ ([u]=a)\},
 \qquad J(v)\ \Longleftrightarrow\ [v]\in\mathcal N .
\end{equation}
A statement using a value requires a valid presentation.
A larger $\beta$ also works: truncate the given order at a
suitable integer. Changing roots shows transitivity.
The class contains all countable ordinals and is closed under
finite tuples, by taking a common bound and joining presentations.
Here we use that $D(t)$ is closed under finite joins and arithmetic
operations, and $r\in D(t)$ implies $D(r)\subseteq D(t)$.
Indeed in either $\Sigma^1_3$ bit definition one may existentially
supply $r$ and check each of its bits by the corresponding
$\Sigma^1_3(t)$ formula. Integer quantifiers preserve the
pointclasses in use by countable choice. The same substitution
works for the two-sided comparisons of presentations above.

\begin{theorem}[Selection on presentations]\label{t:low}
Let $P(v,u)$ be $\Pi^1_3$. On $J\times J$, suppose that $P(v,u)$
depends only on $[v]$ and $[u]$. Write $E$ for the set of $a\in\mathcal N$ with
some $y\in\mathcal N$ satisfying $P(a,y)$ in this sense.
There is a $\Pi^1_3$ subrelation on $J\times J$ consisting of
all presentations of the graph of a function $f$ on $E$.
Moreover there are fixed $\Sigma^1_3$ formulas for the two bit
values of an output $u_v$ such that
\[
        [v]=a\in E \quad\Longrightarrow\quad
             u_v\in D(v),\qquad [u_v]=f(a).
\]
The bit formulas need be complementary only on these inputs.
\end{theorem}

For $a\in E$, the first uniformization chooses the name of a
solution for each presentation of $a$. Among the names that occur on a nonmeager
set of enumerations of $S_a$, we take the least. This fixes
the value $f(a)$. A second uniformization chooses a low
presentation of that value for each presentation of $a$.

\subsection{Three restricted quantifiers}
We use the lightface $\Pi^1_3$ uniformization theorem
\cite[Theorem~6C.5]{Mos} and the first assertion of
\cite[Corollary~6E.2]{Mos}, both with $n=1$. The former needs
$\Det(\boldsymbol\Delta^1_2)$. The latter gives a winning
strategy in $D(t)$ for a player who can win with a
$\Sigma^1_2(t)$ payoff of that player's own. For player II
insert a dummy initial move to make II the first player.

The closure under quantification over order types in (2)
below also appears in \cite[Lemma~3.7]{Common}. We will need
a bound on the complexity of a successful code to pass from
order types to arbitrary values in $\mathcal N$.

\begin{lemma}\label{l:restr}
The following operations preserve $\Pi^1_3$, uniformly in
the displayed inputs.
\begin{enumerate}
\item Quantify existentially over $D(t)$, allowing other free
variables not included in $t$.
\item Quantify existentially over well-orders when the test
depends only on their type. If the test succeeds for some order type, then it succeeds for a
code in $D(t)$, where $t$ collects the free inputs.
\item Quantify existentially over $J$ when the test depends
only on the quantified value. In this case too one can restrict
the search to $D(t)$, with all free inputs collected in $t$.
\end{enumerate}
Moreover $J$ is $\Pi^1_3$.
\end{lemma}
\begin{proof}
For the first assertion, a special case of
\cite[Theorem~4D.3]{Mos}, write $\exists r\in D(t)\,H(r)$ as
\[
 \exists p\in\omega\ \left[
 \forall n\,(L_0\lor L_1)(p,n,t)\ \land\
 \forall r\,\big((\forall n\,\neg L_{1-r(n)}(p,n,t))\to H(r)\big)
 \right].
\]
The first conjunct guarantees that the antecedent in the second
picks out precisely the unique output. Taking equality for $H$
also gives a $\Pi^1_3$ test for membership in $D(t)$.

For the second assertion follow Kechris
\cite[Theorems~1.1 and~1.2]{Kord}, keeping the parameter.
If $\xi$ is the least successful type, the orders of type at
most $\xi$ form a $\Sigma^1_3(t)$ set: require a well-order
and failure on the segment before each point. Write this set
as $\exists v\,B(w,v,t)$ with $B$ in $\Pi^1_2$. Let I write
$w,v$ and II write $r$, with II winning if
\[
 r\in\WO\quad\text{and}\quad
       (\neg B(w,v,t)\ \lor\ w\text{ order-embeds into }r).
\]
This is a $\Sigma^1_2(t)$ payoff and II can write a fixed bound.
Take a winning strategy $\tau\in D(t)$. Its outputs are bounded
by a $\tau$-recursive well-order: form the tree of pairs of
equal-length input prefixes and proposed descending sequences,
rejecting any violation already revealed by the output prefix.
A branch would give a descent. The descending-sequence tree of
each actual output embeds along its input, so the tree rank
bounds all output types. The Kleene--Brouwer order puts extensions first and uses the smaller
digit first at a split. It is a well-order recursive in $\tau$, and
induction on subtrees shows that its order type exceeds the root rank. Thus the entire Kleene--Brouwer order has a code in
$D(t)$ and type strictly above every type in the set. This
bound works for any bounded $\Sigma^1_3(t)$ set of well-orders.
Here the set includes a code for $\xi$, so there is a point of
index $\xi$ in the bounding order. Restriction to its predecessors
uses only the integer naming that point and yields a successful
code in $D(t)$.

For a fixed code of $\beta$ in \eqref{eq:N}, quantify universally
over codes and isomorphisms with it. The first assertion handles
the inner test, and the second the outer ordinal. This proves
the claim about $J$. Now for $H(t,u)$ as in (3),
\begin{align}
 &\exists u\,[J(u)\land H(t,u)] \notag\\
 &\qquad\Longleftrightarrow\
 \exists\beta<\Omega\ \forall w\in\WO_\beta\
    \exists u\in D(w)\,[J(u)\land H(t,u)].                    \label{eq:project}
\end{align}
Use a bound for the successful value from left to right; take
any one code from right to left. By (1) and (2) one may take
$w\in D(t)$ and then $u\in D(w)\subseteq D(t)$.
\end{proof}

\subsection{Category and names}
We use cylinders $[s]$ of infinite sequences extending a finite
string $s$ in a nonempty countable discrete alphabet. A numbering
of the alphabet is part of the input. We record the category
calculation since both its complexity and its invariance matter.
See \cite[Theorem~2.2.5(b)]{Kcat} under projective determinacy and
\cite[Exercise~6G.11(a)]{Mos} for the game argument.

\begin{lemma}\label{l:category}
For a $\Sigma^1_3$ set, the test for whether it is nonmeager in a
given cylinder is $\Sigma^1_3$. Such sets and their complements have the
Baire property. If a map on a comeager set of sequences takes
countable ordinal values and its comparison relation has the
Baire property on the square, some fiber is nonmeager.
\end{lemma}
\begin{proof}
Write the test as $\exists r\,H(g,r)$ with $H$ in $\Pi^1_2$.
Starting at the cylinder, the players alternately append nonempty
strings; I also plays one digit of $r$ each turn and wins on $H$.
The game is determined. If I wins, the set is comeager after
the first move. Indeed, at each history just after I plays,
require a point in the current cylinder to extend some move of
II followed by the prescribed response. Off that cylinder there
is no requirement. These are countably many dense open conditions,
since II can reach any subcylinder. Meeting them recursively
produces a play giving the point and a witness.
If II wins, start with the empty history and use all histories
just after II plays. Impose the corresponding requirement for
\emph{each} next witness digit. Now every proposed witness at
a point meeting all the conditions can be refuted by a play,
so the projection is meager. Existence of a winning strategy
for I is $\Sigma^1_3$. The union of the cylinders of comeagerness
agrees with the set modulo a meager set: outside the closure of
that union every basic subcylinder gives II a win, and the
boundary is nowhere dense. This works on products as well.

For the last assertion let the map be $h$. If each fiber were
meager, then for each $t$ in the domain the set of $s$ with
$h(s)\le h(t)$ would be meager, since $h(t)$ is countable.
The comparison would be meager by Kuratowski--Ulam
\cite[Theorem~8.41(ii)]{Kechris}. Indeed, on any open rectangle of
comeagerness, intersect each dense open requirement with each
basic subcylinder of the first factor and project to the second.
The resulting dense open sets give a comeager section at some
$t$, a contradiction. The comparison and its transpose cannot
both be meager since they cover the square of the domain.
\end{proof}

For subsets of an infinite ordinal, the names in
\cite[Definition~6.3]{Common} use two enumerations, one of
the ordinal and one of a bound. Here the output is given by
a presentation, so we need only enumerate the bound $\beta$.

Number finite sequences of ordinals by maximum entry, then length,
then lexicographically, putting the empty sequence first. The
countable ordinals index exactly the finite sequences of countable
ordinals. Use a number $\xi$ for data $(\beta,p,s)$ with
$\omega\le\beta<\Omega$, $p\in\omega$ and $s\in\beta^{<\omega}$,
writing the entries of $s$ after $\beta,p$. Reject other formats.
To decode from a well-order of type $\xi$, supply a sufficiently
long countable well-order of letters and an isomorphism of all
sequences before the proposed one with the given order.
Require all letters of the proposed sequence to occur in the
supplied order. This ensures that all earlier sequences are
available. The checks are arithmetic apart from well-foundedness.
One can
equally require a property for every correct decoding since
one exists and they all give the same ordinal data.

For a surjection $g:\omega\to\beta$ let $w_g$ order the indices
of first occurrences by their values. Say that $\xi$ \emph{names}
$[u]$, written $N(\xi,u)$, if $J(u)$ and for comeagerly many
$g\in[s]$ in $\beta^\omega$,
\begin{equation}\label{eq:name}
 g\text{ is onto and }\quad
 \exists r\in D(w_g)\ [C_p(w_g,r)\land [r]=[u]].
\end{equation}

\begin{lemma}\label{l:names}
On codes, $N$ is $\Pi^1_3$ and invariant in both arguments.
Every element of $\mathcal N$ has a name, and a name gives at
most one value.
\end{lemma}
\begin{proof}
Use the integer domain of the order for $\beta$ as alphabet.
The inner test is $\Pi^1_3$ by Lemma~\ref{l:restr}; apply
Lemma~\ref{l:category} to nonmeagerness of its negation and
negate. Relabeling the letters by an order isomorphism preserves
the first-occurrence code and carries the cylinder homeomorphically
to the other cylinder. If two values have this name, take a
common successful $g$ and use single-valuedness of $C_p$.
Conversely choose $\beta$ in \eqref{eq:N}, increasing it to
at least $\omega$. The success sets for the countably many $p$
cover the comeager set of surjections. One is nonmeager, hence
comeager in some cylinder by the Baire property.
\end{proof}

\subsection{The first nonmeager fiber}
\begin{proof}[Proof of Theorem~\ref{t:low}]
For a presentation $v$ and an order $d$ let
\[
 A(v,d)\ \Longleftrightarrow\
 J(v)\land d\in\WO\land
       \exists u\,[J(u)\land P(v,u)\land N(|d|,u)] .
\]
By Lemma~\ref{l:restr} this is $\Pi^1_3$ and its domain is the
$\Pi^1_3$ test $[v]\in E$. It depends only on $[v],|d|$.
Uniformize $A(v,d)\land d\in D(v)$ by a $\Pi^1_3$ graph $T(v,d)$.
The restriction preserves the domain by the ordinal assertion
of Lemma~\ref{l:restr}. Let $\zeta(v)$ be the output order type.

On the domain, comparisons of $\zeta(v)$ with an ordinal code
or with $\zeta(v')$ have $\Pi^1_3$ definitions for both signs.
Ask for the unique outputs in $D(v)$ and $D(v')$ and test the
desired initial-segment comparison or its negation. By negating
the opposite definitions we also have $\Sigma^1_3$ formulas.
This use of totality on the domain is why we do not simply ask
for the least $\xi$ satisfying $A$.

Fix $a\in E$. For a surjection $g:\omega\to S_a$, use indices
of first occurrences, the membership relation of the actual
values and the root for $a$ to form $v_g$. Put
\[
 H(a,\xi)\ \Longleftrightarrow\
 \{g\in S_a^\omega:g\text{ is onto and }\zeta(v_g)=\xi\}
                     \text{ is nonmeager}.
\]
Every presentation of $a$ identifies its alphabet bijectively
with $S_a$. Relabeling induces a homeomorphism giving literally
the same $v_g$ at corresponding sequences. Lemma~\ref{l:category}
applied to the comparison on surjections gives some $\xi$ with
$H(a,\xi)$, including when $S_a$ is a singleton.

On the domain, $H$ has both a $\Sigma^1_3$ and a $\Pi^1_3$ test.
For the first use nonmeagerness directly. For the second ask for
some cylinder where the complement is meager, using the other
polarity of the comparison. Include nonsurjections in that
complement. The search for a cylinder is over integers.
Consequently the following condition is $\Pi^1_3$:
\[
 M(v,d):\quad [v]\in E,\quad d\in\WO,\quad H([v],|d|),\quad
    \forall j\in\dom(d)\ \neg H([v],|d{\upharpoonright}{<j}|).
\]
Here the restriction is to predecessors in $d$. The resulting
type depends only on $a$. Indeed, if $M(v,d)$ holds, there is a surjection $g$ with
$\zeta(v_g)$ equal to the order type of $d$. Thus $A(v_g,d)$
holds. By invariance, $A(v',d)$ holds for every presentation $v'$
of $a$.

Finally restrict $J(v)\land J(u)\land P(v,u)$ by
\[
           \exists d\in\WO\,[M(v,d)\land N(|d|,u)] .
\]
The ordinal quantifier preserves $\Pi^1_3$. The name gives exactly
one value on each nonempty section. By \eqref{eq:project} we can
now restrict to $u\in D(v)$ and uniformize again. For each bit value, ask whether the last graph has an output in
$D(v)$ with that bit value at the given position. These are $\Pi^1_3$ tests. Negating the opposite ones gives
the promised bit formulas.
\end{proof}

%% file: common.tex
\section{The common domain and its extension}\label{s:common}

We identify the domain of Theorem~\ref{t:low} without using its
selection conclusion. We need only the restricted quantifiers
and the names. We first recall the true restriction argument
of \cite[Lemma~3.1]{Common} and the description of the common
reals in \cite[Theorem~3.6]{Common}. We keep track of which
sets are countable in $V$ and which are countable in $X$.

\subsection{Common reals}
For a real $z$ put
\[
 Q(z)=\{x:\exists\beta<\Omega\ \forall w\in\WO_\beta\
                                  x\in D(z\oplus w)\}.
\]
Call $B$ \emph{bounded at $z$} if for every $\Pi^1_3(z)$
relation $P(x,t)$ the predicate $\exists x\in B\,P(x,t)$ is
$\Pi^1_3(z)$ in $t$. The following is the relativized
Martin--Solovay characterization; see
\cite[Theorem~(3B-3)]{Ksets} and \cite[Theorem~2.1]{Kord}.
We give details on the parameters and the comparisons used
inside models.

For a $\Pi^1_3(z)$ set $B$, use the comparison of
Section~\ref{s:diagrams} on $B(x),B(y)$. Player I challenges $x$ and player II challenges $y$. Player II
receives the award when $d(x)\le d(y)$ and $d(x)\ne\infty$,
including ordinal ties. Let $C(x,y)$ mean
that II can avoid I's award, and $C'(x,y)$ that I can avoid
II's award. Both assertions are $\Sigma^1_3(z)$.
If either point is in $B$, they are complementary and a true
point beats a false one.

We use this comparison both in $V$ and internally in $X$.
In $X$ the perfect set and Baire properties follow from
determinacy \cite[Theorem~2.7]{KW}. For projective sets in
$V$ one can apply the same result in $L(\R)$: the open sets
and countable sequences of closed nowhere dense sets witnessing
the Baire property have real codes, and all reals are present.

\begin{lemma}\label{l:trace}
On $B$ the comparison $C$ is a prewellordering. For $z\in X$,
$B\cap X$ is an initial segment of the internal prewellordering
of $B^X$, with whole equivalence classes, and belongs to $X$.
\end{lemma}
\begin{proof}
Copying moves proves reflexivity and composing responses proves
transitivity. If I wins, II can use that strategy in the reversed
game, feeding each incoming move to the simulated opponent after
producing the prescribed move. This proves totality. Given a
strictly descending sequence $x_0,x_1,\ldots$, take I's winning
strategies for the adjacent games $(x_i,x_{i+1})$. In each round
let all first players move, then use each next first player's
move as the preceding second player's move. This gives an infinite
strict descent of ordinal ranks. The argument works internally
with $\DC$ as well.

Every true point in $X$ is internally true, since a witness to
its failure would persist by Shoenfield absoluteness
\cite[Theorem~8F.10(i)]{Mos}. Both strategy assertions go up
by the same absoluteness. An internal
predecessor or peer of a true point cannot be false externally,
and the comparisons on true points agree. In $X$ cut the
internal quotient at the ordinal which is the length of this
true segment. This gives $B\cap X$ without requiring a parameter-free definition
of the length of the segment in $X$.
\end{proof}

We will use the following consequence of the perfect set game
\cite[Exercise~6E.5]{Mos}. If a $\Sigma^1_3(t)$ set contains no
continuous injective image of $2^\omega$, all its elements are
recursive in one $\tau\in D(t)$. Indeed, express membership as
$\exists r\,H(x,r)$ with $H$ in $\Pi^1_2(t)$. I plays a nonempty
binary string and one digit of $r$ at a time; II adds one bit to
the string. I wants $H$ for the concatenation $x$ and the witness.
A winning strategy for I would give the injection as a function
of II's bits. Take a winning strategy $\tau$ for II by
\cite[Corollary~6E.2]{Mos}. For a true $x$ and a witness there
is a compatible history, possibly empty, from which no further
round agrees with both. Otherwise one can continue forever.
Hardwire this history, the next witness digit and the next bit
of $x$. For each nonempty further prefix of $x$ played by I,
the response must be the opposite of the next bit. This computes
$x$ from $\tau$.

\begin{proposition}\label{p:Q}
$Q(z)$ is the largest set bounded at $z$. Its membership and
restricted projection tests are uniform in $z$. If $B$ is bounded
at $z$ and $P$ is $\Pi^1_3(z)$, then
\begin{equation}\label{eq:basis}
  \exists x\in B\,P(x,t)\quad\Longrightarrow\quad
              \exists x\in B\cap D(z\oplus t)\,P(x,t).
\end{equation}
\end{proposition}
\begin{proof}
Equality as a test gives $B\in\Pi^1_3(z)$. By
\cite[Theorem~6C.5]{Mos}, uniformize $x\in B\land P(x,t)$
in $x$. Restricted projection now reads
either bit of the unique output, proving \eqref{eq:basis}.
For $Q(z)$ membership follows from Lemma~\ref{l:restr};
for projection repeat \eqref{eq:project} with $D(z\oplus w)$
and keep $x\in Q(z)$ in the brackets. This gives uniformity.

To prove maximality, we first show that $B$ is countable. Otherwise projective
determinacy gives a continuous injection of $2^\omega$ into $B$
by the perfect set game above without witness digits. With the
table $c$ of such an injection as a free variable, any projection
$\exists a\,R(a,c,t)$ of a $\Pi^1_3(z)$ relation could be written
as a projection over $x\in B$: require $x$ in the image and $R$
for every preimage. Image membership is arithmetic by compactness,
using finite tables for successive output prefixes. This would put
the diagonal complement of a universal $\Pi^1_3(z,c)$ predicate
on integers in $\Pi^1_3(z,c)$, a contradiction.

Let $\nu$ number the $C$-classes of $B$ from zero. For $q\in B$
the interval through $q$ is defined by $C(x,q)$ and its complement
by $C'(x,q)$. The interval is countable. By the preceding game
its elements are recursive in a single $\tau\in D(z\oplus q)$.
List the total binary computations from $\tau$, filter by the
two membership tests and record the comparisons by their two
tests. The resulting list and comparison table are in
$D(z\oplus q)$ by substitution, using integer subdomains and
first representatives to omit repetitions.

For $w\in\WO$ the requirement $q\in B$ and $\nu(q)\ge |w|$
is $\Pi^1_3(z)$ in $q,w$. Ask in $D(z\oplus q)$ for a well-ordered
list of points of $B$ strictly increasing below $q$, whose order
does not embed into any proper initial segment of $w$. Strict
comparison of true points uses the negation of reverse $C$.
The full list of earlier classes exists by the table just
constructed, and the converse follows from the order types.
Fix $x\in B$ and take any code $w$ of $\nu(x)$. The test just
described has a solution, namely $x$. By \eqref{eq:basis} it has
a solution $q\in B\cap D(z\oplus w)$. Since $\nu(q)\ge\nu(x)$,
the list through $q$ contains $x$, so
$x\in D(z\oplus q)\subseteq D(z\oplus w)$. The point $q$ may
depend on $w$, but the same ordinal $\nu(x)$ works for every
code. Thus $x\in Q(z)$.
\end{proof}

We recall two consequences. The first removes an ordinal
parameter \cite[Proposition~3.8]{Common}. For any $\gamma<\Omega$,
\begin{equation}\label{eq:erase}
             \bigcap_{w\in\WO_\gamma}Q(z\oplus w)=Q(z).
\end{equation}
Indeed the union of these intersections over $\gamma$ is bounded
at $z$: in the projection argument for $Q(z)$ replace the inner
$D$ by $Q$ and retain membership in the union. Use uniformity
and Lemma~\ref{l:restr}(2), then maximality. The reverse inclusion
holds for every $w$. Second, the intersection $B$ of arithmetic
lists $r_n(b,z)$ indexed by a nonempty $\Sigma^1_3(z)$ set $F$
is bounded at $z$ \cite[Lemma~3.5]{Common}. Membership is
$\Pi^1_3(z)$ and
\[
 \exists x\in B\,P(x,t)\quad\Longleftrightarrow\quad
 \forall b\in F\ \exists n\
    [r_n(b,z)\in B\land P(r_n(b,z),t)] .
\]
Indices may have arithmetic validity conditions. Keeping the test
for the whole intersection makes one list enough for the reverse
implication.

\begin{proposition}\label{p:inside}
If $z\in X$, then $Q(z)$ belongs to $X$ and is countable there.
Moreover
\[
          Q(z)=\bigcap\{\R^{Y_b}:G_{T_D}(b),\ z\in Y_b\}.
\]
\end{proposition}
\begin{proof}
By Lemma~\ref{l:trace}, $A=Q(z)\cap X$ belongs to $X$. Every
interval through $q\in A$ is countable in $X$. Indeed, play
the witnessed perfect set game in $X$ for $C(\cdot,q)$. If II
wins, the blocked history argument lists the entire interval
among the reals recursive in that strategy. If I wins, the same
strategy wins in $V$ by Shoenfield absoluteness
\cite[Theorem~8F.10(i)]{Mos}, since the requirement that
every play supplies a correct witness is $\Pi^1_2$.
It would then give a continuous injection of $2^\omega$ into
the external interval through $q$, contradicting the countability
of $Q(z)$.

If $A$ were uncountable in $X$, determinacy in $X$ would give
a continuous injection from Cantor space into $A$. Pull back
the comparison to its square. In $X$ the relation has the Baire
property by determinacy, and the sections with fixed second
coordinate are countable. The rectangle argument of
Lemma~\ref{l:category} makes it and its transpose meager,
although they cover the square. Thus $X$ has a real list of
$A$. If the list omitted a point of $Q(z)$, apply \eqref{eq:basis} with
the list as input to obtain an omitted point low in the join of
$z$ and the list. Lemma~\ref{l:bits} puts this point in $X$, hence
in $A$, a contradiction. This proves the first assertion.
For the equality use the list intersection argument on the
arithmetic lists of reals of the indicated diagrams. The family
is nonempty by Lemma~\ref{l:supply}, so its intersection is
contained in $Q(z)$. The first assertion gives the other inclusion.
\end{proof}

\subsection{A hierarchy of common sets}
We use the operation of \cite[Definition~4.1]{Common} and
the hierarchy of \cite[Equation~(5.1)]{Common}.
If $z$ presents $S$ and $A\subseteq S$, let $a_z(A)$ mark the
positions immediately below the root whose values belong to $A$.
Define
\[
 \mathcal D(S)=\{A\subseteq S:\forall z\ ([z]=S\to a_z(A)\in Q(z))\}.
\]
Here the quantifier ranges over presentations of $S$. Starting
with $W_0=\varnothing$, put $W_{\xi+1}=\mathcal D(W_\xi)$ and
take unions at nonzero limits, through $\Omega$. On a fixed
presentation the test for a string of marks is $\Pi^1_3$:
require the right format and transport the marks along every
rooted isomorphism to another presentation, testing membership
in its $Q$. In particular the marks belong to $Q(z)$, so
$W_\xi$ is hereditarily countable for $\xi<\Omega$.

The next lemma specializes \cite[Lemma~5.1 and Equation~(5.2)]{Common}
to a tail of diagrams. For the successor step we can use the
common reals of diagrams containing a code for the cutoff.

\begin{lemma}\label{l:tail}
For $\xi<\theta_X$ we have $W_\xi\in\HC^X$, and
$W_{\theta_X}\in X$. For $\xi\le\delta<\Omega$,
\begin{equation}\label{eq:tail}
          W_\xi=\bigcap_{\theta_b\ge\delta} V_\xi^{Y_b},
\end{equation}
where here and below the diagrams pass $G_{T_D}$. The levels
are transitive and $W_\xi$ is the rank segment of height $\xi$
in every higher level.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{l:trace} once to the test on pairs of presentations
and marks. This gives in $X$ its true restriction to all internal
pairs. For $S\in\HC^X$ and a presentation $z$ there, all true
marks are in $Q(z)$, hence available and countable there by
Proposition~\ref{p:inside}. Decoding yields exactly $\mathcal D(S)$.
This gives the actual operation on $\HC^X$ as a set in $X$;
recursion there and $\DC$ at countable limits give the first claim.

Prove \eqref{eq:tail} by induction for fixed $\delta$. At a
successor $\nu+1$, a common element $A$ is a subset of
$S=W_\nu$ by transitivity of the models and induction.
Given any presentation $z$ of $S$ and $w\in\WO_\delta$,
every diagram interpretation containing $z\oplus w$ has
height greater than $\delta$ and contains $A$, hence $a_z(A)$.
By Proposition~\ref{p:inside} and \eqref{eq:erase} the marks
belong to $Q(z)$. Conversely the recursion in each model puts
$\mathcal D(S)$ there, and every one of its elements has rank at
most $\nu$. At a limit use the actual rank of the common element
to choose a single smaller level. The intersection formula with
the same tail at two heights gives the rank assertions, and the
endpoint follows by union.
\end{proof}

The axioms at realized heights and at the limit are already
covered by \cite[Theorems~B and~C]{Common}. The extra hypothesis
of Theorem~C holds by the choice of $V_\kappa^{L(\R)}$ in the
proof of Lemma~\ref{l:supply}. We give a direct argument here
because we also need separation for tests on a specified domain.

\begin{lemma}\label{l:zf}
For every realized diagram height $\theta$, $W_\theta\models\ZF$.
Also $W_\Omega\models\ZF$. The restriction of any invariant
$\Pi^1_3$ test on presentations to a set in $W_\Omega$ belongs
to $W_\Omega$. For this last assertion invariance is needed only
on the specified domain.
\end{lemma}
\begin{proof}
By Lemma~\ref{l:tail}, $W_\theta$ is a set in every model on
the diagram tail starting at $\theta$, and is the intersection
of their $\HC$'s. Indeed, the model of height $\theta$ bounds
the ranks, and each point of $W_\theta$ occurs in a lower level
which is hereditarily countable throughout the tail.
Extensionality and foundation follow by transitivity. The empty
set, $\omega$, pairs and unions lie in the intersection by the
corresponding operations in each model. For $x\in W_\theta$
the subsets of $x$ belonging to $W_\theta$ form a set in every
model by separation. They all lie in one fixed level below
$\theta$ by rank, so this power set is hereditarily countable
in each model. Satisfaction for $W_\theta$ as a set structure
is absolute. Separation and replacement therefore give the same
sets in all these models, and replacement images are internally
hereditarily countable by $\DC$.

In $V$ take witness functions for the countably many formulas
over $W_\Omega$. For each $\xi<\Omega$, countability of $W_\xi$ gives an $\eta$
with $\xi<\eta<\Omega$ such that every witness function sends
finite tuples from $W_\xi$ into $W_\eta$. The club of limit closure points meets the club of
Lemma~\ref{l:supply}, giving $W_\theta\prec W_\Omega$ for a
realized height. This proves $\ZF$ at the endpoint.

Finally take a tail high enough that the given domain lies
in a lower level. In each interpretation apply
Lemma~\ref{l:trace} to the code test and use internal presentations
of the elements. Invariance gives exactly the same subset in
every model. Its rank is bounded by the rank of the domain,
so \eqref{eq:tail} applies. Fixed additional parameters from
$W_\Omega$ can be included as coordinates of the domain.
\end{proof}

\subsection{Identifying the domain and proving choice}
At a realized height, the proofs of
\cite[Propositions~6.4 and~6.5]{Common} use names for subsets of
ordinals to establish choice. At the
limit $W_\Omega$ we first show that each such subset has a low
presentation relative to every code of a suitable ordinal.
The resulting well-orders then allow us to code arbitrary
elements of $W_\Omega$ by sets of ordinals.
\begin{proposition}\label{p:identify}
$\mathcal N=W_\Omega$ and $W_\Omega\models\ZFC$.
\end{proposition}
\begin{proof}
For $a\in\mathcal N$ take a tail starting above its rank and an
ordinal witnessing \eqref{eq:N}. Each interpretation on the tail
has a code for the ordinal, hence a presentation of $a$ by
Lemma~\ref{l:bits}. Apply \eqref{eq:tail}.

\smallskip\noindent\emph{Subsets of ordinals.}
Suppose $A\subseteq\alpha$ belongs to $W_\Omega$ and
$\omega\le\alpha<\Omega$. For $w\in\WO_\alpha$ let $a_w$ mark
the positions representing members of $A$. Every interpretation
containing $w$ has height greater than $\alpha$ and contains
$A$ by Lemma~\ref{l:tail} and the rank bound. Hence $a_w\in Q(w)$.

For surjections $g:\omega\to\alpha$, let $\beta(g)$ be the
least $\beta\ge\omega$ such that
\[
       \forall d\in\WO_\beta\quad a_{w_g}\in D(w_g\oplus d).
\]
Its comparison on pairs of enumerations is projective in a code
for $(\alpha,A)$: give codes for the successful types and check
failure on all smaller initial segments. It has the Baire property
by projective determinacy. By Lemma~\ref{l:category} one $\beta$
occurs on a nonmeager set. Taking the product with surjections
$h:\omega\to\beta$ gives a nonmeager set covered by the countably
many tests
\[
                   C_p(w_g\oplus w_h,a_{w_g}).
\]
One test holds comeagerly on a product of cylinders. Fix this
$p$ and the two prefixes.

Now take \emph{arbitrary} codes of $\alpha,\beta$, using their
integer domains as alphabets. For the position of $\xi<\alpha$
and bit $i$, ask whether nonmeagerly many pairs of surjections
in the specified rectangle satisfy
\[
       \neg L_{1-i}(p,k,w_g\oplus w_h),
             \qquad k=\text{first occurrence of }\xi\text{ in }g.
\]
This is $\Sigma^1_3$ by Lemma~\ref{l:category}. On the comeager
success set it is exactly the test that the membership bit of
$\xi$ in $A$ is $i$. The prefixes need only finitely many
integer positions in each given presentation. Thus the marks
are low in the given two codes. From any code of a sufficiently
large fixed type we can cut out both orders and attach a root
to the marked ordinals, identifying repetitions by the matrix
construction. This proves $A\in\mathcal N$; finite ordinals
require only finitely many bits.

\smallskip\noindent\emph{Choice.}
For $\lambda<\Omega$ the subsets in $W_\Omega$ of ordinals
$\alpha\le\lambda$ lie in one externally countable level.
Each now has a name by Lemma~\ref{l:names}. In $V$, choose $\chi<\Omega$ large enough that each such set has a
name below $\chi$.
In $W_\Omega$ form the product of its power set of $\lambda$
with $\chi$. From a presentation of an ordinal $\xi<\chi$,
the nodes immediately below its root, ordered by membership,
give a code of type $\xi$. Thus Lemma~\ref{l:names} gives an
invariant $\Pi^1_3$ test on presentations of pairs in this
product. By Lemma~\ref{l:zf} its restriction belongs to
$W_\Omega$. Each set has a least name below $\chi$, and distinct
sets have distinct least names. Restrict the resulting well-order
to the subsets of each $\alpha\le\lambda$. The orders are independent of
any sufficiently large bound since all earlier names were tested.

Fix $\eta<\Omega$. First in $V$ order the levels through
$W_\eta$ recursively. At a successor use the preceding order
to turn each subset into a subset of an ordinal, then compare
least names. At limits order by first appearance and within each
group by that stage's order. All order types in this recursion
are countable in $V$. Choose one $\lambda<\Omega$ above them all.
The family just obtained for $\lambda$ allows $W_\Omega$ to
repeat the very same recursion: its rank levels are the actual
$W_\xi$ and induction gives the same orders. Thus $W_\Omega$
can well-order each level, proving choice.

\smallskip\noindent\emph{Arbitrary sets.}
In $W_\Omega$ well-order $S_a$ for $a\in W_\Omega$. Record
membership on the order type as a subset of an ordinal by
numbering pairs in order of maximum and then lexicographically.
Take a countable ordinal above the type of $S_a$, the type
of the pair order and a bound from \eqref{eq:N} for the subset.
From any code for this ordinal one obtains low codes for the
subset and both types, with the root marked by an integer.
To match the pair numbering to the subset, use the unique
order isomorphism, whose bits in
both signs have analytic witnesses. Restricting to the root
gives a low presentation of $a$. This proves the reverse inclusion.
\end{proof}

\subsection{Arbitrary ranks}
We use the potential interpretation of an invariant definition
on $\HC$ in the sense of Ulrich, Rast and Laskowski
\cite[Lemmas~2.3--2.5 and Definition~2.6]{URL}. In this instance
we need control of the rank segments and their elementarity.

\begin{theorem}\label{t:U}
There is a parameter-free definable transitive class $U$ containing
all ordinals, unchanged by set forcing, with
\[
     U\models\ZFC,\qquad
     U\cap\HC^V=V_\Omega^U=W_\Omega=\mathcal N\prec U.
\]
For any set $a$, membership in $U$ is equivalent to $J(v)$ for
a presentation of $a$ in any extension making $a$ hereditarily
countable.
\end{theorem}
\begin{proof}
$L(\R)$ has the actual $\HC$ by collapse, and computes $W_\Omega$
correctly: at each countable stage the level, its subsets and
their presentations are hereditarily countable, and the tests
are on reals. For $\xi<\Omega$ a real can present $(\xi,W_\xi)$.
Absoluteness for $L(\R)$ with this real parameter keeps that
level unchanged in every extension. The level at the old
$\Omega$ remains their union. To compare the two endpoints,
use presentations of parameters in $W_\Omega^V$ to ask in
$L(\R)$ about satisfaction at its own first uncountable ordinal.
For a set-generic extension $V[G]$ put $\Omega'=\omega_1^{V[G]}$.
The same question there refers to the new endpoint, so
\[
               W_\Omega^V=W_\Omega^{V[G]}
                            \prec W_{\Omega'}^{V[G]} .
\]

For any ordinal $\eta$ force with $\max(\omega,\eta)^{<\omega}$
ordered by end extension. In two mutually generic extensions
the computed levels $W_\eta$ agree in the product extension
by the preceding paragraph. Their common value belongs to the
ground. Recall the product argument: a common subset of a ground
set is decided pointwise by any pair of conditions forcing
equality of its two names. A split on one side contradicts a
decision on the other. For an arbitrary common set, induction
on rank puts all its members in the ground; bound them by a
ground rank level and apply the subset argument. Two different
possible ground values could again be forced on opposite sides.
Thus the top condition forces a single ground value $U_\eta$.

In an arbitrary extension repeat this definition and take a
further generic for the same collapse over that extension.
It is generic over the original ground as well, proving that
$U_\eta$ is unchanged. Comparing in a joint collapse shows
that the $U_\eta$ are compatible rank segments. Define
$U=\bigcup_{\eta\in\Ord}U_\eta$. This is a first-order definition
by the forcing relation. It gives $V_\eta^U=U_\eta$ and all
ordinals, by the corresponding facts at countable heights.

For each infinite $V$-cardinal $\mu$, collapsing $\mu$ this way
makes $\mu^+$ the new first uncountable ordinal: each integer
position of a name for a sequence of ordinals has at most $\mu$
possible values. In that extension $U_\xi=W_\xi$ for every
$\xi<\mu^+$, since $\xi$ is now countable. Taking the union
of these rank segments gives $U_{\mu^+}=W_{\mu^+}$ there,
without collapsing $\mu^+$ itself. These unboundedly many segments form an elementary chain. To compare
two of them, pass from the smaller collapse to the product extension.
The product has the same cardinality as the larger forcing.
The chain includes $W_\Omega$, so its union is an elementary
extension of $W_\Omega$. For $\xi<\Omega$, each $W_\xi$ is countable in $V$, and every set
in $\HC^V$ has rank below $\Omega$. Hence
$U\cap\HC^V=W_\Omega$. The same argument applies in every
set-generic extension. In one where $a$ is hereditarily
countable, Proposition~\ref{p:identify} therefore gives
$a\in U$ exactly when $J(v)$ holds for a presentation $v$ of
$a$. The class $U$ is unchanged, so the answer is independent
of the extension.
\end{proof}

%% file: tests.tex
\section{Recovering invariant tests}\label{s:tests}

\input{coverage}

\subsection{Restriction and extension}
Call a relation on $U$ \emph{uniform} if some fixed pure formula
without additional parameters gives its truth value in every $X$
on all tuples from $U$. Write $\mathfrak R$ for these relations.
A reading of a relation is such a formula, with no constraint
on its values outside $U$. Write $\exists^U\mathfrak R$ for the
relations $\exists y\in U\,P(a,y)$ with $P\in\mathfrak R$.
We treat finite tuples as one input when convenient.

A predicate on $J$ is \emph{two-sided} if its two polarities
have $\Sigma^1_3$ definitions there. Both must be invariant
under change of presentation. They need not be complementary
off $J$. For a relation on $U$, its \emph{trace} is the test
on presentations of inputs from $U\cap\HC^V$.

\begin{theorem}\label{t:tests}
Taking traces induces the following bijections, in each finite
arity, with formulas identified by their extensions on the
indicated domains:
\begin{align*}
  \mathfrak R &\ \longleftrightarrow\
               \text{two-sided predicates on }J,\\
  \exists^U\mathfrak R &\ \longleftrightarrow\
               \text{invariant }\Pi^1_3\text{ predicates on }J.
\end{align*}
Every relation on the left is definable in $U$ in the pure
language. Each uniform relation has pure $\Sigma_2$ readings
in the models for both polarities.
\end{theorem}

For an invariant test $B$ on $J$ of either kind, write
$\widehat B(a)$ for its answer in an extension making $a\in U$
hereditarily countable. This is well defined. Invariance on $J$
is a statement of second-order arithmetic, so it persists by
Section~\ref{s:diagrams}. In a further extension each old
presentation retains its answer. Two conditions forcing opposite
answers could be put in a product, a contradiction. This is
the comparison of \cite[Lemma~2.3]{URL}.

\begin{lemma}\label{l:upper}
Each relation on the left has the stated kind of trace and is
recovered from that trace by the hat operation.
\end{lemma}
\begin{proof}
For a reading of $P\in\mathfrak R$, ask for a $T_D$ diagram
whose interpretation contains the presented arguments and gives
a positive answer. Ask separately for a negative answer.
The two tests are $\Sigma^1_3$ by the address calculation in
Section~\ref{s:diagrams}. Every $T_D$ interpretation is itself
a model $X$ by Lemma~\ref{l:decode}, hence contains $U$ by
Proposition~\ref{p:aux}. Since such diagrams exist and the
readings agree, the tests are complementary on $J$.
Fix a diagram in $V$ that passes the test for $T_D$. The assertion
that its reading agrees with these tests on all inputs from $J$
is a statement of second-order arithmetic with the diagram as a
parameter. In any extension we can therefore read
the answer on a newly countable old input using this very diagram.
Its interpretation and truth values are unchanged. This proves
recovery; it does not assert persistence for arbitrary definitions
of models.

For later use, if $B(v,u)$ is any invariant $\Pi^1_3$ test on
$J\times J$ and $J(v)$, then
\begin{equation}\label{eq:lift}
 \exists y\in U\ \widehat B([v],y)
 \quad\Longleftrightarrow\quad
 \exists u\,[J(u)\land B(v,u)].
\end{equation}
For the forward direction, collapse the given witness to make it
hereditarily countable. A presentation of it then witnesses the
right side in the extension. By absoluteness with the old real
parameter $v$, the existential statement already holds in $V$.
The converse is immediate. For $P$ take $B$ to be the negation
of its negative test on codes. Lemma~\ref{l:restr} gives the
$\Pi^1_3$ bound in \eqref{eq:lift}. The same equivalence holds
in every extension, using the same $U$ and the same $\widehat B$.
Consequently the projected trace also recovers the relation
at every rank. If two traces agree on $J$ in $V$, that agreement
persists, proving injectivity on each line.
\end{proof}

\subsection{Strategies for externally complementary games}
The converse on the first line of Theorem~\ref{t:tests}
requires a strategy available to every $X$. We obtain its name
in $U$. The forcing relation used to find low reals in the
next lemma is that of $V$, not that of $U$.

\begin{lemma}\label{l:outer}
Let $\PP\in U$ be a poset, and let $g$ be $\PP$-generic over
$V$. For every $x\in\R^{U[g]}$,
\[
                      D^{V[g]}(x)\subseteq U[g].
\]
In particular, if two $\Sigma^1_2(x)$ awards partition the
plays in $V[g]$, then $U[g]$ contains a winning strategy for
the winning side in $V[g]$.
\end{lemma}
\begin{proof}
Use bit names $c\subseteq\omega\times\PP$, with
$n\in x_c(g)$ if some $p\in g$ has $(n,p)\in c$.
Every real in $U[g]$ has such a name in $U$: take the conditions
forcing each positive bit of a given name. A name only locally
forced to be a real can first be restricted below that condition
and read as empty off it.

For $c\in U$ and a fixed $\Pi^1_3$ formula $R$ we claim
\begin{equation}\label{eq:outer}
     \{(n,q): q\Vdash_{\PP}^{V} R(\check n,x_c(\dot g))\}\in U.
\end{equation}
Suppose first that $\PP$ (including its order) and $c$ are
hereditarily countable in $V$. On a presentation of these data
every subset of $\omega\times\PP$ is coded by a real. For a fixed arithmetic matrix the forcing test on these names is
arithmetic in the codes. For example, $q$ forces a positive bit in
row $n$ of $c$ exactly when every extension of $q$ has a further
extension below some $p$ with $(n,p)\in c$. For negation, rule out any stronger condition forcing the
subformula. For an existential quantifier over the integers,
require that extensions forcing an instance be dense below $q$.
The recursion is for a fixed formula.

For a prefix $\forall x\,\exists y\,\forall z$ over reals,
use the same prefix over bit names and require the given
condition to force the matrix. Indeed, every real in an extension
has a bit name, and for each name for $x$ the maximum principle
in $V$ gives a name for $y$ below that condition when the
existential assertion is forced. These quantifiers range over
\emph{all} bit names in $V$. Thus the test is $\Pi^1_3$ and
invariant on presentations of $(\PP,c,n,q)$. The domain with
$\PP,c$ fixed and $(n,q)$ varying belongs to $W_\Omega$ by
Theorem~\ref{t:U}. Lemma~\ref{l:zf} gives \eqref{eq:outer}
by restriction and projection to $(n,q)$.

For arbitrary data, first force over $V$ to make the data
hereditarily countable. The table is unchanged. If an old positive condition
had an extension forcing failure in the new universe, take
a generic through that extension for the \emph{old} poset.
In the product extension the $\PP$-coordinate is also generic
over $V$. The real given by $c$ is the same, and the projective
assertion in the $\PP$-extension of $V$ persists to the product.
This is a contradiction. An old condition not forcing success
has an old extension forcing failure, to which the same argument
applies with reversed polarity. Now use the invariance of $U$.

Let $T$ be the table in \eqref{eq:outer} and put $x=x_c(g)$.
By the truth lemma in $V[g]$,
\[
 V[g]\models R(n,x)\quad\Longleftrightarrow\quad
                     \exists q\in g\ ((n,q)\in T).
\]
The right side defines a set of integers in $U[g]$ by separation
from $T$ and $g$. We need no agreement between $U[g]$ and $V[g]$
on the formula $R$ itself. Applying this to a bit definition of
a real in $D^{V[g]}(x)$ proves the inclusion. For the last assertion
apply projective determinacy and \cite[Corollary~6E.2]{Mos}
in $V[g]$ to the winning side's own award, interchanging
players if necessary. The resulting strategy is low in $x$.
Its avoidance of the opposite award is absolute by
\cite[Theorem~8F.10(i)]{Mos}. We have used complementarity in
$V[g]$, not just on the plays in $U[g]$.
\end{proof}

\begin{lemma}\label{l:syntax}
In $\ZF$, for a fixed pure $\Pi_1$ formula $\psi$, the
assertion that there are $\PP$-names $\vec\tau$ such that
\[
              \mathbf 1_\PP\Vdash
                      \psi(\vec\tau,\dot g,\check{\vec b})
\]
has a pure $\Sigma_2$ expression in $\PP,\vec b$. We may
also form $\PP=S_a^{<\omega}$ from an input $a$.
\end{lemma}
\begin{proof}
Supply the names and a set of names closed under taking
subnames, with ordinal ranks decreasing to subnames. Verify
the pair format, conditions and ranks by bounded quantifiers.
For standard names supply the recursion on a transitive set
containing the parameters, and for $\dot g$ use the pairs
$(\check p,p)$ for $p\in\PP$.

For a fixed bounded formula, forcing at a given condition can
be certified by a set table. For membership $\sigma\in\tau$
require densely below the condition an extension $q$ with
$q\le p$ for some $(\pi,p)\in\tau$ and $q$ forcing
$\sigma=\pi$. For $\sigma\subseteq\tau$ require, for each
$(\pi,p)\in\sigma$, that every common extension of $p$ and
the condition force $\pi\in\tau$. Equality uses both inclusions.
These joint clauses recurse on the pair of name ranks sorted
in decreasing order, with equality and its two inclusion tests
taken together. A negation is forced if no stronger condition
forces the negated subformula. Conjunction uses both entries,
and a bounded
existential quantifier uses the membership density clause with
the subformula tested at the member name. Take all conditions,
subformulas and assignments from the closed set of names,
checking finite products in both directions. All table clauses
are bounded, and recursion gives the unique answers.

Express $\neg\psi$ by an existential quantifier over sets
followed by a bounded matrix. Keep the proposed tuple of names fixed. If the top
condition does not force $\psi$, some condition forces
$\neg\psi$. We can strengthen that condition to one
forcing the matrix for a witness name. This name may depend
on the strengthening. The witness name need not occur in the original set
of names: include in the counterexample a larger set closed
under subnames, its ranks and the table for the matrix on
this larger set. Conversely, any such certified instance
precludes the top condition from forcing $\psi$. All checks
on the counterexample are bounded. Thus one universal block
after the proposed names and their data suffices.

For the indicated poset, supply $\omega$, the successive
unions starting with $\{a\}$ and their union $S_a$, and the
strings by length with the end-extension order. Check the
empty string, each one-letter extension and the converse
decomposition by bounded quantifiers. This adds no alternation.
\end{proof}

We specify how to use the lemma with strategies. From the
union of the generic filter on $S_a^{<\omega}$ take the
first-occurrence presentation $v_g$ of $a$. It has a fixed
bit name: use strings long enough to verify the relevant
positive bit of the domain, root or membership relation.
Equivalently, one can supply its name and force the defining
equations. The format checks use only bounded quantifiers
over the supplied sets and integers, with the arithmetic
tables included. For a given strategy, failure to avoid the
opposite award is $\Sigma^1_2$ in the reals. A set witness
consists of a compatible play, an auxiliary real and an
ordinal ranking of the associated recursive tree, decreasing
along extensions. Include the tree and finite computation
records, checking every integer node. The existence of such
a ranking is equivalent to well-foundedness also in $\ZF$,
since the nodes are well-orderable. Thus avoidance is pure
$\Pi_1$. For a sequence of strategies a counterexample includes
the offending integer. This use of names does not require a
set listing all the reals of a forcing extension.

\begin{lemma}\label{l:two}
For any two-sided test the two answers of its extension have
pure $\Sigma_2$ readings in every $X$.
\end{lemma}
\begin{proof}
Let $D_i(v)$ be its two $\Sigma^1_3$ formulas, $i=0,1$.
For $a\in U$ form $\PP=S_a^{<\omega}$. For each $j=0,1$, use $\neg D_{1-j}(v)$ as the test for side $j$
in the comparison game. Write $\mathrm{Av}_i(v,\sigma)$ if
$\sigma$ is a strategy for side $i$ that avoids the award for side
$1-i$.
For answer $i$ ask in $X$ whether there is a name $\tau$ with
\[
             \mathbf 1_\PP\Vdash\mathrm{Av}_i(v_{\dot g},\tau).
\]
This is a pure
$\Sigma_2$ question by Lemma~\ref{l:syntax}.

In every outer generic extension $V[g]$ the two tests are
complementary and give the fixed answer for $a$. The true
side wins by playing a challenge to the false test. By
Lemma~\ref{l:outer} it has an avoiding strategy in $U[g]$.
Consequently, the top condition forces over $U$ that such a
strategy exists: any condition forcing otherwise can be met
by an outer generic. The maximum principle in $U$ supplies a
single name $\tau$. By Proposition~\ref{p:aux} it belongs to
every $X$, and by Lemma~\ref{l:fixed} it passes there, since
the generic presentation and strategy are the same reals at
the same filter. Conversely, any name passing in any $X$
gives an avoiding strategy in $V[g]$ by the same lemma.
The false side has no such strategy there.
\end{proof}

\subsection{One name for a witness}
For the second line of Theorem~\ref{t:tests}, we must represent
a positive answer by a single witness in $U$. We adapt the argument of \cite[Lemma~7.1 and Proposition~7.3]{Common},
using a comeager set of generics and two reals obtained from a
single enumeration.
Here the ground model for this calculation is $U$, in place of
a countable level $W_\theta$. When the data
are hereditarily countable in $V$, we read the answer in $U[g]$
for comeagerly many $U$-generics $g$ in $V$. For arbitrary
data we first force them to be hereditarily countable.

For $a\in U$ choose in $U$ an infinite ordinal $\alpha$ and
a surjection $e:\alpha\to S_a$. Write $\PP_\alpha=\alpha^{<\omega}$.
For a surjection $g:\omega\to\alpha$, let $t_g$ consist of the
comparison bits $g(i)<g(j)$ and the presentation $v_g$ obtained
from first occurrences in $e\circ g$. The first component recovers
$\alpha$ and $g$: quotient the comparison by ties and collapse
its order. The second component alone need not do this.

\begin{lemma}\label{l:sandwich}
If $a,\alpha,e\in W_\Omega$, then for comeagerly many
$g\in\alpha^\omega$, $g$ is $\PP_\alpha$-generic over $U$ and
\begin{equation}\label{eq:sandwich}
              D(t_g)\subseteq\R^{U[g]}\subseteq Q(t_g).
\end{equation}
\end{lemma}
\begin{proof}
The dense subsets of $\PP_\alpha$ in $U$ lie in one rank
segment below $\Omega$. There are only countably many of them
externally, so the generics are comeager. We must also arrange
that $U[g]$ can recover the correct bits for the low reals.

\needspace{5\baselineskip}
For a universal $\Pi^1_3$ predicate $T(n,t)$ with integer
indices and inputs paired in $n$, put
\[
 C^*=\{(n,s):T(n,t_g)\text{ holds for comeagerly many
                           surjections in }[s]\}.
\]
Treat failure to be onto as failure of the test.
This is an invariant $\Pi^1_3$ test on presentations of the
data $(a,\alpha,e,n,s)$: use the positions for the members
of $\alpha$ as letters and apply Lemma~\ref{l:category} to
the complement. Relabeling preserves the two components of
$t_g$. Thus $C^*\in W_\Omega$ by Lemma~\ref{l:zf}.

For comeagerly many $g$, simultaneously for all $n$, the
answer is positive exactly when $(n,s)\in C^*$ for some
prefix $s$ of $g$. Indeed, the union of the positive cylinders
agrees with the truth set modulo a meager set by the Baire
property. This puts the actual integer truth table in $U[g]$,
and hence each real low in $t_g$.

For the other inclusion, every $T_D$ interpretation containing
$t_g$ recovers $g$ from its comparison bits and contains $U$
by Proposition~\ref{p:aux}. It can therefore evaluate every
$U$-name at $g$. Apply Proposition~\ref{p:inside}. Here we are
taking $U$-generics in $V$, not the outer generics of
Lemma~\ref{l:outer}; the comeager set in the first inclusion
is essential to this argument.
\end{proof}

As in the proof of \cite[Lemma~7.2]{Common}, we will use
$D(t)$ to find a witness and $Q(t)$ to check that any witness
found in the extension gives the right answer.

\begin{proof}[Completion of the proof of Theorem~\ref{t:tests}]
For an invariant $\Pi^1_3$ predicate $B(v)$ use the odd-level
Spector--Gandy theorem \cite[Exercise~6E.7]{Mos} on the second
component $v$ of $t$. We need only the low-witness equivalence
of \cite[Main Theorem, (12)]{MM}, with $n=1$ and a recursive
index.
There is a $\Pi^1_2$ kernel $H$ with
\begin{equation}\label{eq:sg}
 B(v)\ \Longleftrightarrow\
 \exists x\in D(t)\ H(t,x)
 \ \Longleftrightarrow\ \exists x\in Q(t)\ H(t,x).
\end{equation}
Code Baire space by real graphs,
including the format test in $H$. The second equivalence is
\eqref{eq:basis}. We recall a short proof of the first to
specify why the restriction to low witnesses matters.

Compare $B(v)$ on side $0$ with $y\in D(t)$ on side $1$ by
the game of Section~\ref{s:diagrams}. Let $x$ code $y$ and
a strategy for $0$ avoiding award $1$; this is a $\Pi^1_2$
check $H(t,x)$, without a check that $y$ is low. If $B(v)$
fails and $y$ is low, side $1$ wins. Suppose $B(v)$ holds.
If side $1$ won for every low $y$, the assertion that $1$ can
avoid award $0$ would define $D(t)$ by a $\Sigma^1_3(t)$ test:
for nonlow $y$, side $0$ wins. This is impossible, since the
perfect set game in Section~\ref{s:common} would give a single
$\tau\in D(t)$ computing every real in this countable set,
whereas the Turing jump of $\tau$ is also in $D(t)$.
Thus $0$ wins for some $y\in D(t)$ and by
\cite[Corollary~6E.2]{Mos} has a strategy in
$D(t\oplus y)=D(t)$. This proves the required equivalence.

We claim that for any $\alpha,e$ as above,
\begin{equation}\label{eq:force}
 \widehat B(a)\quad\Longleftrightarrow\quad
      U\models\mathbf 1_{\PP_\alpha}\Vdash
                         \exists x\,H(t_{\dot g},x).
\end{equation}
First let the data be in $W_\Omega$ and take $g$ as in
Lemma~\ref{l:sandwich}. If $\widehat B(a)$ holds, then $B(v_g)$
holds in $V$. By \eqref{eq:sg} we may take a witness in
$D(t_g)$, hence in $U[g]$. Conversely, any real witnessing
$H(t_g,x)$ in $U[g]$ belongs to $Q(t_g)$, so it gives $B(v_g)$
by the other equivalence in \eqref{eq:sg}. In both directions
Shoenfield absoluteness \cite[Theorem~8F.10(i)]{Mos} applies
to $H(t_g,x)$ with the witness fixed. Each cylinder in $\alpha^\omega$ contains a $U$-generic $g$ in $V$
satisfying \eqref{eq:sandwich}, since these generics form a
comeager set. Thus no condition can force the opposite answer. This proves \eqref{eq:force}.
For arbitrary data first make the tuple hereditarily countable
by outer forcing. The preceding argument then applies, and both
$U$ and its fixed forcing assertion are unchanged. In particular
\eqref{eq:force} defines $\widehat B$ in $U$ without parameters.

In $U$ a positive answer on the right of \eqref{eq:force} is
equivalent to the existence of a set $C\subseteq\omega\times\PP_\alpha$
such that
\begin{equation}\label{eq:bitname}
 \mathbf 1_{\PP_\alpha}\Vdash H(t_{\dot g},x_C(\dot g)),
 \qquad x_C(g)=\{n:\exists s\subset g\ ((n,s)\in C)\}.
\end{equation}
Here $s\subset g$ means that $s$ is an initial segment of $g$.
To obtain $C$, take a maximal
antichain of conditions each forcing a particular name to witness
the assertion. Choose the names in $U$, first bounding their
ranks by the least possible ranks at those conditions. Below
each antichain member put in row $n$ all conditions forcing
its name to have bit $n$ equal to one. The row is read correctly
by any generic meeting that member, by the truth lemma.
This use of choice is in $U$, not in $X$.

Finally ask directly in $X$ for the format checks on the
given $(a,\alpha,e,C)$ and the forcing assertion
\eqref{eq:bitname}. For inputs in $U$ the format agrees by
transitivity and Proposition~\ref{p:aux}. Reject malformed
inputs. Otherwise $\PP_\alpha$ and the bit names for
$t_{\dot g}$ and $x_C(\dot g)$ are identical: a sufficiently
long string verifies each positive bit. Lemma~\ref{l:fixed}
applied to the $\Pi^1_2$ kernel $H$ gives agreement between
$X$ and $U$ on this test. The comparison concerns \emph{the given $C$}. It does not
require the two models to agree on the existence of a name. Thus
one existential quantifier over $U$ for $(\alpha,e,C)$
suffices. Together with Lemmas~\ref{l:upper} and~\ref{l:two}
this proves both bijections and definability, since a two-sided
test also has a $\Pi^1_3$ definition on $J$.
\end{proof}

%% file: coverage.tex
Which relations on $U$ can all the models read in the same way?
To restrict such a relation to presentations, we first show that
every $X$ contains $U$, using a Woodin cardinal in $\HOD^X$.
For the converse we recover answers from forcing names. When
we use a winning strategy for this recovery, the awards are
complementary on all plays in the ambient extension.

\subsection{Comparing fixed names}
We use set forcing with a greatest condition. Write $g$ for
a generic filter and, for finite-string forcing, also for its
union. The following observation applies with or without
choice in the inner class.

\begin{lemma}\label{l:fixed}
Let $M$ be a transitive class model of $\ZF$ containing all
ordinals, definable with set parameters in $V$. Use the same
poset $\PP\in M$, condition $p$ and tuple of names in $M$
on both sides. Then $M$ and $V$ agree on whether $p$ forces
a bounded assertion about the values of these names. They
also agree for a $\Pi^1_2$ test on named reals, provided $p$
forces the indicated real format.
\end{lemma}
\begin{proof}
Through any $q\le p$ take a $V$-generic $g$. This filter
is also $M$-generic. In $V[g]$ we can refer to the ground $V$
by the ground-model definability theorem
\cite[Theorem~5]{FHR}, relativize the original definition of
$M$ to $V$, and evaluate its names. We use this theorem for
the $\ZFC$ ground, not for $M$. Each specified name has
the same value by recursion. Now $M[g]$ and $V[g]$ agree
by transitivity for bounded assertions and by
\cite[Theorem~8F.10(i)]{Mos} for the real tests, since $M[g]$
contains all ordinals. If one side forced the assertion at
$p$ and the other did not, take $q$ forcing its negation
on the latter side. The forcing theorem gives a contradiction
in the two extensions. This argument uses no choice of a
witness name in $M$.
\end{proof}

The lemma also applies to the conjunction of a bounded format
check with a real test on the data it specifies, when the
format determines the real parameters absolutely. For two inner
classes sharing the data, compare each with $V$. The existential
assertion that \emph{some} name passes a test is a different
matter.

\subsection{Reading sets of ordinals}
Fix a real $t$. Let $\mathcal D_t$ consist of sets $A\subseteq\alpha$
for which there are a finite tuple of ordinals $\vec\zeta$ and
two $\Pi^1_3(t)$ formulas with the following property. In
\emph{every} set extension in which $\alpha,\vec\zeta$ are
countable, for each $\xi<\alpha$ and every tuple of well-order
codes for $\alpha,\vec\zeta,\xi$, exactly one formula holds.
Its index in $\{0,1\}$ is the membership bit of $\xi$ in $A$.
We fix the formulas and $\vec\zeta$ before applying any of
these tests.

\needspace{5\baselineskip}
\begin{lemma}\label{l:allcodes}
Every set of ordinals in $U$ belongs to $\mathcal D_\varnothing$.
\end{lemma}
\begin{proof}
Let $A\subseteq\alpha$ belong to $U$. In an extension making
$\alpha$ countable, $A$ is hereditarily countable, so by
Theorem~\ref{t:U} and Lemma~\ref{l:names} it has an ordinal
name $\zeta$ in the sense of \eqref{eq:name}. Fix a condition
forcing this assertion for that particular ground ordinal.
Given codes of $\alpha,\zeta,\xi$, the test for bit $i$ asks
for a presentation $u$ on $J$ with $N(\zeta,u)$ and with
$\xi\in[u]$ if $i=1$, $\xi\notin[u]$ if $i=0$.
On valid codes membership can be checked by matching the
ordinal with an immediate member of the root. The tests are
$\Pi^1_3$ by Lemma~\ref{l:restr}(3), and uniqueness of the
value named gives the correct answer on all such codes.

If another collapse could give an incorrect answer, force
a failure at a specific $\xi$ and tuple of codes, and put
that condition in a product with the first one. In the first
extension the assertion for all presentations of the ordinal
data at $\xi$ is a statement of second-order arithmetic, using
fixed codes for the ordinals and the actual ground bit. In
the second extension the failure is likewise a real-parameter
assertion. Both persist to the product by
Section~\ref{s:diagrams}, a contradiction.
\end{proof}

Now fix a model $X$ with $t\in X$. Write
$\theta=\theta_X$ and $H_t=\HOD_t^X$, where $t$ is a single
additional parameter. We construct in $H_t$ a table of answers
for tuples below $\theta$. The entries must be verifiable
even for pairs of formulas which do not define the two sides
of a membership test.

A question $q$ consists of the indices of two $\Pi^1_3(t)$
formulas and a finite tuple of ordinal inputs. Let $\beta$
be the maximum of $\omega$ and the inputs, and let
$\PP_q=\beta^{<\omega}$. Its generic enumeration of $\beta$
gives a code for each input $\eta\le\beta$ by keeping first
occurrences of ordinals below $\eta$. Use these codes in the
comparison game of Section~\ref{s:diagrams}, with ties going
to side $0$. The awards $E_0,E_1$ are disjoint $\Sigma^1_2$
conditions. They need not exhaust the plays.

For an uncountable cardinal $\lambda$, write $\mathsf{Tab}(t,\lambda,C)$
for the following first-order requirement. The set
$C\subseteq\lambda$ records exactly one label $i\in\{0,1,2\}$
for each question with inputs below $\lambda$. Code the question
and label together by the ordering of finite sequences in
Section~\ref{s:choice}. Every such code is below $\lambda$:
the predecessors use a bounded alphabet of cardinality less
than $\lambda$. For each entry there must be an ordinal
$\delta>\lambda$, a condition in
\[
             \PP_q\times\operatorname{Col}(\omega,\delta)
\]
and a real name which that condition forces to have the following
property:
\begin{itemize}
\item for $i<2$, it is a strategy for side $i$ avoiding
award $E_{1-i}$;
\item for $i=2$, it is a play receiving neither award.
\end{itemize}
Use finite strings also for the collapse. The set $C$ records only the label. For label $2$ a single play
receiving neither award suffices, regardless of what strategies
the players may have. Neither a large cardinal property of
$\delta$ nor determinacy of all these games occurs in $\mathsf{Tab}$.
For a given candidate real both kinds of verification are
$\Pi^1_2$.

\begin{lemma}\label{l:labels}
There is $C\in H_t$ such that $\mathsf{Tab}(t,\theta,C)$ holds in $H_t$
and in $\HOD_{t,r}^X$ for every real $r\in X$.
\end{lemma}
\begin{proof}
By \cite[Theorems~5.1 and~5.6]{KW} in $X$, the supremum
$\delta$ of the ordinals onto which there is an
$\mathrm{OD}_{t,\varnothing}$ surjection from $\omega^\omega$
is Woodin in the $\ZFC$ model $H_t$. In $X$ the map sending
well-order codes to their types and all other reals to
$\theta$ maps onto $\theta+1$. Hence $\delta>\theta$.
The ordinal $\theta$ is an uncountable cardinal in every
inner model of $X$ with all ordinals.

Work in $H_t$ and first force with $\PP_q$ for one of the
indicated questions. Its size is less than $\delta$, so
$\delta$ remains Woodin \cite[Corollary]{HW}. In this
intermediate ground the real parameters of both awards are
available. Put $\nu=\delta^+$ there. Build two trees on
$\omega\times\nu$, one for each award, as follows. A play receives the award if and only if there is a real
for which a specified tree, recursive in the data, is well-founded. Record that real
and an assignment of ordinals below $\nu$ to the nodes, strictly
decreasing along extensions. Use a fixed pairing of integers
and ordinals below $\nu$ for the second coordinate. Reject a
finite approximation as soon as a violation is visible, using
finite computation histories for the recursive tests. A branch
then gives exactly such a witness and ranking.

After $\operatorname{Col}(\omega,\delta)$, $\nu$ is still
uncountable by the size of the forcing. Every countable
well-founded tree in this last extension has a ranking below
$\nu$, so the projections of the two intermediate-ground
trees there are precisely $E_0,E_1$, including on new plays.
If some play is missed by both projections, it witnesses label
$2$. Otherwise the projections are complementary there.
Apply \cite[Lemma~6.11]{Neeman} over the intermediate ground,
with move set $\omega$ and the two trees just constructed.
The game is determined \emph{in the collapse extension}, giving
one of the other two labels.

The second forcing consists of finite strings of ordinals below
$\delta$, so it is the same poset before and after forcing with
$\PP_q$. We can therefore use the product in the definition of
$\mathsf{Tab}$. For this question take a product name in $H_t$
whose value in the extension is the strategy or the missed play. By the truth lemma
some condition in the generic filter forces the required check
for that name and label. In $H_t$ take the least available
label for each question by separation. All witnessing conditions
and names are available in $\HOD_{t,r}^X$, since $H_t$ is
contained in that class. The finite strings and ordinal coding
are identical. Apply Lemma~\ref{l:fixed} to the specified
witnesses, comparing both classes with $V$. Thus the same table satisfies the requirement in the larger
class, even if some labels are no longer the least available.
\end{proof}

\begin{lemma}\label{l:raise}
Let $N$ be $H_t$ or $\HOD_{t,r}^X$ for $r\in\R^X$.
For every ordinal $\gamma$ there is an elementary map
$j:N\to N'\subseteq N$ into a transitive class containing
all ordinals, fixing all reals of $N$, with $j(\theta)>\gamma$.
\end{lemma}
\begin{proof}
First work in $X$. By Martin's cone argument
\cite[Proposition~28.4]{Kan}, a Turing-invariant set of reals
or its complement contains a cone. Indeed, let the players
produce the two halves of a join, with the first player aiming
at that set. For every real computing a winning strategy the
opponent can play that real, making the join of the same degree.
By $\DC$ we can choose a base for each of countably many
cones. The join of the bases computes each of them, so the
cone above the join lies in every one of the given cones. Send each degree to the supremum of the types
of the well-orders recursive in it. This is below $\theta$,
and the preimage of every tail contains a cone.

Restrict the resulting ultrafilter to the subsets of $\theta$
in $N$. The restriction is definable in $X$ from the same
parameters as $N$, and its members belong to $N$, so it belongs
to $N$. It is nonprincipal and $\theta$-complete in $N$: each
shorter sequence there is countable in $X$.

Work now \emph{inside $N$}, writing $m$ for this ultrafilter.
Take $\gamma+1$ positions. A representative consists of a
finite increasing support $s$ of positions and a function
on $\theta^{|s|}$ with set values. Compare two representatives
by equality or membership on the union of the supports,
using iterated $m$-almost-everywhere quantifiers with the
leftmost coordinate outermost. Unused coordinates do not
affect comparisons. The induction for \L o\'s's theorem
uses choice only on a set of tuples at the existential step:
collect witnesses on the tuples where they exist, choose one
per tuple and use a default elsewhere. Thus the map by constant
functions is elementary.

To see that the quotient is set-like, fix a representative
$(s,f)$. For a predecessor, replace every value outside
$\bigcup\operatorname{ran}(f)$ by $\varnothing$. On the joint
support this leaves the function unchanged wherever the
membership comparison holds, hence on a set of full measure.
For all finite predecessor chains at once we can use the
transitive closure of $\operatorname{ran}(f)\cup\{\varnothing\}$
as a common bound on the values. The finite supports also form
a set, so we may take the quotient of this set of representatives
inside $N$. If there were a descending
sequence, choose representatives within this set bound and
order the countable union of their supports by position.
Assign coordinates in this order, keeping each required
membership comparison true for almost all remaining coordinates
in the iterated sense. At a position, each comparison using it allows an $m$-large
set of choices by the outermost remaining quantifier. The
sequence of these sets belongs to $N$, so their intersection
belongs to $m$. At a limit position each comparison has used
only finitely many earlier coordinates. The assignments would give an actual descending
membership sequence. Consequently the predecessor closures
collapse to transitive sets and the collapses agree.

The resulting class contains all ordinals since the constant
images of ordinals are unbounded. Since $j$ fixes $\omega$ and each integer, $n\in j(x)$
if and only if $n\in x$ for every real $x$ of $N$ and every
integer $n$.
The coordinate projections are strictly increasing below
$j(\theta)$, since $m$ contains every tail. This gives
$j(\theta)\ge\gamma+1$. The collapsed sets lie in $N$;
we have not used countable completeness of $m$ in $V$.
\end{proof}

\begin{lemma}\label{l:solovay}
For every $C\subseteq\theta$ in $X$ there is a real $r\in X$
with $C\in L[r]$.
\end{lemma}
\begin{proof}
We recall Solovay's argument \cite[Theorem~28.5]{Kan}.
Work in $X$. Player I writes a real $w$ and II writes a
sequence of rows, each with a bit indicating whether to use
it. Player II wins if $w\notin\WO$, or if the active rows
are well-orders whose types form exactly $C\cap\beta$ for
some $|w|<\beta<\theta$. No active row is needed for the
empty set.

A winning strategy for I would give only well-orders, bounded
in type below $\theta$. Indeed, pair finite reply prefixes
with descending sequences of the same length realizable in
some output extending that history. A branch would give an
actual descent by continuity of the strategy, so the countable
tree has countable rank by $\DC$. Each output's tree of descents
embeds along its replies. Taking $\beta$ strictly above the
bound, II could write a fixed list for $C\cap\beta$,
a contradiction. Take a winning strategy $r$ for II.

For $\xi<\theta$ use finite strings on $\max(\omega,\xi)$ in
$L[r]$ to obtain a first-occurrence code of $\xi$. Through
every condition an $L[r]$-generic can be found in $X$.
Indeed, the family of dense sets in $L[r]$ is well-orderable
there and its members can be coded by reals in $X$ using one
enumeration of the poset. If this family were uncountable in $X$, the coding would yield
an injection of $\theta$ into $\R$. This is impossible under $\AD$:
the range
would be well-orderable and, by \cite[Theorem~2.7]{KW},
would contain a perfect subset, making
all reals well-orderable. Thus $\DC$ suffices to meet the
dense sets. In each such extension the response by $r$ has
an active row isomorphic to the input exactly when $\xi\in C$,
by absoluteness of well-order types. Testing in $L[r]$ whether
the top condition forces such a row therefore recovers $C$ by
separation on $\theta$.
\end{proof}

\begin{proposition}\label{p:aux}
For every model $X$,
\[
         U\subseteq\HOD^X,\qquad
         U\subseteq L[r]\subseteq X\quad\text{for some real }r\in X.
\]
In particular $U\subseteq X$. The real may depend on $X$.
\end{proposition}
\begin{proof}
Fix $t\in\R^X$. Take $C$ from Lemma~\ref{l:labels}, then
$r$ from Lemma~\ref{l:solovay} for this $C$. We show that
every $A\subseteq\alpha$ in $\mathcal D_t$ belongs to both
$H_t$ and $L[r]$. The real $r$ is fixed before $A$.

Take the two defining formulas and $\vec\zeta$ for $A$.
For each of $N=H_t$ and $N=\HOD_{t,r}^X$ use
Lemma~\ref{l:raise} with $\gamma$ above $\alpha$ and all
entries of $\vec\zeta$. With $\rho=j(\theta)$ we have
\[
                N'\models\mathsf{Tab}(t,\rho,j(C)).
\]
This quantifies over \emph{all} questions below $\rho$,
not just the images of questions below $\theta$. In particular
it covers the indicated formulas with inputs
$\alpha,\vec\zeta,\xi$ for each $\xi<\alpha$.

For any one such entry take the witnessing condition and
name in $N'$. This class is definable from the original class
and the parameters for the construction. By Lemma~\ref{l:fixed}, the same condition in $V$ forces the check
for this very name. Pass to a $V$-generic extension through that
condition. All the input ordinals are now countable.
By the definition of $\mathcal D_t$ exactly one formula holds
on these particular codes. Every play receives an award,
so the label is not $2$. The true side wins by playing a
fixed challenge to the false formula. A strategy avoiding the
opposite award cannot be on the false side, as is seen by
playing it against this challenge. Thus the label is exactly
the required membership bit.

Consequently $A$ can be obtained by separation from $j(C)$
and the ordinal data, without access to $j$ or the witnessing
names. In the first construction $j(C)\in H_t$. In the
second, $N$ sees $C\in L[r]$ since it contains $r$ and all
ordinals. By elementarity $N'$ sees $j(C)\in L[r]$; this
is the very same $L[r]$, since $j(r)=r$ and $N'$ contains all
ordinals. This proves both inclusions for $\mathcal D_t$.

Take $t=\varnothing$ and apply Lemma~\ref{l:allcodes}.
Every set in $U$ can be recovered from a set of ordinals in
$U$ and ordinal parameters: well-order its transitive closure
including the root in $U$, code membership by ordinal pairs,
and specify the root. Both classes can perform the same collapse,
which proves the proposition.
\end{proof}

%% file: selection.tex
\section{Uniform selection in the original models}\label{s:selection}

For $P\in\mathfrak R$ let $E$ be the class of all $a\in U$
such that $\exists y\in U\,P(a,y)$. We seek a single formula whose section at each $a\in E$ is
the same singleton in every $X$, even when the output ranges
over all of $X$. For $a\in U$ put
\[
                    s(a)=\max(\aleph_0,|S_a|)^U.
\]
We first select the value externally, then recover it internally.
The size estimate will use the same value in both steps.

\subsection{A persistent choice}
\begin{lemma}\label{l:persistent}
Let $B(v,u)$ be invariant and $\Pi^1_3$ on $J\times J$.
On the domain of $\exists y\in U\,\widehat B(a,y)$ there is
a function $f$ with $\widehat B(a,f(a))$. Its graph belongs to
$\exists^U\mathfrak R$. In any set extension in which $a$ is
hereditarily countable, the bit formulas of Theorem~\ref{t:low}
for $B$ give a presentation of this same $f(a)$ on every
presentation of $a$.
\end{lemma}
\begin{proof}
Take the invariant graph on presentations from
Theorem~\ref{t:low}. The assertions that it uniformizes by value
and that the bit formulas produce codes for those values are
statements of second-order arithmetic. They hold in every
extension. By \eqref{eq:lift}, after making $a$ hereditarily
countable there is a solution on $J$ precisely for the indicated
domain. The selected output belongs to the old $U$ by
Theorem~\ref{t:U}.

Conditions deciding the ground-model output are dense below
any condition forcing a given name to denote the selected value:
if the name has rank $\beta$, its value belongs to the ground
set $U\cap V_{\beta+1}$. A name forced to lie in this set can
be decided on a dense set of conditions, by the forcing clause
for membership in a check name. Two different decisions,
even for different collapses, would give two different outputs
in the product. The old presentations there retain their answers,
contrary to uniqueness by value. This is the persistent-function
argument of \cite[Proposition~2.14(1)]{URL}, now applied to a
function on sets. The extended graph is exactly the hat of the
selected graph, so Theorem~\ref{t:tests} gives the complexity
assertion.
\end{proof}

\begin{lemma}\label{l:recover}
Fix $B$ as in Lemma~\ref{l:persistent} and let $f$ be the
function constructed in its proof. There is a pure $\Sigma_2$
formula $F(a,y)$, without further parameters, such that for
each $a$ in the domain of $f$,
\begin{equation}\label{eq:singleton}
     \text{for every }X\text{ and every }y\in X,\qquad
                  X\models F(a,y)\ \Longleftrightarrow\ y=f(a).
\end{equation}
\end{lemma}
\begin{proof}
Let $D_i(v,n)$ be the two $\Sigma^1_3$ bit formulas from
Theorem~\ref{t:low} and put $\PP=S_a^{<\omega}$. As in
Lemma~\ref{l:two}, compare $\neg D_{1-i}(v_g,n)$ for
$i=0,1$ at each $n$. For a proposed record
$d=(u,\vec\sigma,h)$ let $\Phi(v_g,d,y)$ require:
\begin{enumerate}
\item $u$ codes a rooted extensional relation on a subset of
$\omega$, with every node reachable from the root;
\item $h$ is an injective map on its nodes, with root value
$y$, and the members of $h(k)$ are exactly the images under
$h$ of the predecessors of $k$;
\item $\vec\sigma$ is a sequence of strategies indexed by
$\omega$. At $n$, $\sigma_n$ plays for side $u(n)$ and avoids
the opposite award in the comparison at $n$.
\end{enumerate}
The first two requirements are bounded checks, using integer
codes of finite paths. The map $h$ itself proves well-foundedness.
The last check on the specified sequence is $\Pi^1_2$ in the
real data and has the pure $\Pi_1$ form described after
Lemma~\ref{l:syntax}. Define $F(a,y)$ in each $X$ by
\begin{equation}\label{eq:selector}
 \exists\ \PP\text{-name }\dot d\quad
       \mathbf 1_\PP\Vdash\Phi(v_{\dot g},\dot d,\check y).
\end{equation}
By that lemma this is pure $\Sigma_2$.

\smallskip\noindent\emph{One name works in every model.}
Fix $a$ in the stated domain and take any $V$-generic $g$.
In $V[g]$ the bit formulas give a real $u_g$ low in $v_g$
with $[u_g]=f(a)$ by Lemma~\ref{l:persistent} and
Theorem~\ref{t:low}. At every bit the awards partition the
plays in $V[g]$ and side $u_g(n)$ wins. By
Lemma~\ref{l:outer}, $u_g\in U[g]$ and for each $n$ a strategy
for this side avoiding the opposite award belongs to $U[g]$.
Fix $u_g$. For each $n$, form in $U[g]$ the set of strategies
for side $u_g(n)$ that avoid the opposite award.
This definition uses only $v_g,u_g,n$ and the fixed tests.
Each set is nonempty by the preceding argument and absoluteness
of avoidance. Choice in $U[g]$ gives the sequence. The relation
coded by $u_g$ is well-founded there, and uniqueness of collapse
gives the same map as in $V[g]$, with root $f(a)$.

Thus the top condition forces over $U$ that the entire record
with root $\check{f(a)}$ exists. Any condition forcing otherwise
would belong to some outer generic filter, contradicting the
construction above. The maximum principle
in $U$ gives one name for this record. The name belongs to
every $X$ by Proposition~\ref{p:aux}. At a common filter its
values coincide, including the collapse map. Hence it passes
\eqref{eq:selector} in every $X$ by Lemma~\ref{l:fixed}.

\smallskip\noindent\emph{No other output passes.}
Suppose $X$ accepts any name in \eqref{eq:selector} for
$y\in X$. Apply Lemma~\ref{l:fixed} to this name in $X$ and
$V$, and evaluate it at a $V$-generic $g$. Its code, strategies
and collapse satisfy $\Phi$ in $V[g]$. At each $n$ the proposed
strategy must be for
side $u_g(n)$: a strategy for the other side could be played
against a true winning strategy. Thus the proposed code equals
$u_g$ at this filter. The collapse map sends the root to $y$, so $y=[u_g]=f(a)$.
Neither $y$ nor the proposed name was assumed to belong to $U$.
The codes at different filters need not coincide.
\end{proof}

\begin{lemma}\label{l:size}
The value recovered in \eqref{eq:singleton} satisfies
$s(f(a))\le s(a)$.
\end{lemma}
\begin{proof}
Work in $U$ with $\lambda=s(a)$. By the proof of
Lemma~\ref{l:recover}, for the name $\dot d$ chosen there,
\[
    \mathbf 1_{S_a^{<\omega}}\Vdash
             \Phi(v_{\dot g},\dot d,\check{f(a)}).
\]
The range of the named collapse
is precisely $S_{f(a)}$, by reachability and the two directions
of the membership check. Thus the forcing makes this particular
set countable. Its size in the ground cannot exceed $\lambda$:
otherwise an injection of $\lambda^+$ into it would make
$\lambda^+$ countable after forcing. The poset has size at
most $\lambda$, so each integer position in a name for a
sequence of ordinals has at most $\lambda$ possible values,
ruling out a surjection onto $\lambda^+$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:main}]
Take $B$ to be the $\Pi^1_3$ trace of $P$ from
Lemma~\ref{l:upper}. Then $\widehat B=P$. Apply
Lemmas~\ref{l:persistent}--\ref{l:size}. The chosen pair
belongs to $U$, so agreement on $P$ gives the original reading
in each model. The shared name in \eqref{eq:selector} witnesses
the new definition of the output. It need not supply common
witnesses for existential quantifiers inside the original
reading of $P$. The identity relation attains the bound.
\end{proof}

For instance, require $y$ to consist of an ordinal $\alpha$
and a bijection $\alpha\to a$. The format and bijection checks
are absolute on $U$-inputs, and choice in $U$ gives such a pair.
Theorem~\ref{t:main} selects one such pair in every model, with
$\alpha=0$ for the empty set and $\alpha=n$ for an $n$-element
set. For infinite $a$ even the order type need not have been
specified. This does not well-order the full real set of an
arbitrary model of determinacy, nor need the selected orders
on nested sets be initial segments of each other.

\subsection{Total functions and failure reports}
\begin{proposition}\label{p:converse}
Suppose one pure formula gives a unique output in each model
for every $a\in U$, and the outputs agree as actual sets.
Every output belongs to $U$. The function has a pure $\Sigma_2$
reading as in \eqref{eq:singleton} and obeys the same size bound.
\end{proposition}
\begin{proof}
By Proposition~\ref{p:aux} all $T_D$ interpretations contain
every input from $U$. For $a\in W_\Omega$ the common output
$y$ is externally hereditarily countable. In one such diagram,
use a $c_i$ above the rank of $a$ to give $a$ an address
supported below a countable index bound. By the same-table existential clause the unique output
has such an address as well. A later countable index bounds
its rank by the corresponding $c_j$, below which countably many
addresses suffice for all its descendants. Now $y$ belongs to
every interpretation. Take a tail starting above its countable
rank and apply \eqref{eq:tail}.

Fix a passing $T_D$ diagram in $V$. By the address test, the assertion that
every $J$ input has a $J$ output satisfying the formula in the
interpretation of this diagram is a statement of second-order
arithmetic.
Make any $a\in U$ hereditarily countable. This assertion persists
and the old interpretation is unchanged. Its unique old answer
must therefore lie in $U$ by Theorem~\ref{t:U}. The graph is now
a uniform relation on $U$, so Theorem~\ref{t:main} recovers
the given function.
\end{proof}

\begin{proposition}\label{p:failure}
For $P\in\mathfrak R$ a selector can be required to have no
output in any model at every $a\in U\setminus E$ if and only
if $E\in\mathfrak R$. Equivalently, one can then give an explicit
uniform negative answer. This need not be possible.
\end{proposition}
\begin{proof}
For such a selector, every $X$ has an output at each $a\in E$ and
none at any $a\in U\setminus E$. Thus asking in $X$ whether an
output exists gives a uniform reading of $E$. Conversely,
conjoin a positive reading of $E$ with the selector and use a
negative reading for failure. Both readings can be $\Sigma_2$
by Theorem~\ref{t:tests}. In this case the selected graph on
$U$ is uniform as well.

For strictness take a universal lightface $\Pi^1_3$ predicate
on pairs of integers. Its diagonal cannot be $\Sigma^1_3$:
otherwise its complement would be a section of the universal
predicate, a contradiction at that section's index. Interpret
the diagonal on presentations of
finite ordinals, rejecting all other values. This is an invariant
$\Pi^1_3$ predicate: finite ordinal values can be recognized
arithmetically on valid codes. The second line of
Theorem~\ref{t:tests} gives a representation by one existential
quantifier over $U$. The first line rules out uniformity, by
substitution of recursive presentations of the integers.
\end{proof}
A negative answer here concerns witnesses in $U$. It need not
rule out witnesses in the model answering the question.

\subsection{The least domain for existential witnesses}
Let $\UU=(U,\in,(P)_{P\in\mathfrak R})$, using only finitely
many specified symbols in each formula. Complexity refers to
the L\'evy hierarchy in this language. In classifying relations
we allow free variables but no fixed parameters. Put
\[
                K=\{[v]:v\in D,\ v\text{ a presentation}\}.
\]
It is transitive by changing roots, and $K\subseteq\mathcal N$.
A point of $K$ can be named in every model: read the bits of its
code by Lemma~\ref{l:bits}, then collapse. Supplying both the real domain, as in \eqref{eq:table}, and
the collapse map gives a pure $\Sigma_2$ formula. We prove the converse, also with a fixed
real parameter, in Appendix~\ref{s:appendix}.

\begin{corollary}\label{c:K}
We have $\Sigma_1(\UU)=\exists^U\mathfrak R$ and
$\Delta_1(\UU)=\mathfrak R$. Theorem~\ref{t:main} also gives
selection for $\Sigma_1(\UU)$ relations, with a
$\Sigma_1(\UU)$ graph. The induced structure on $K$ is the
least $\Sigma_1$-elementary substructure of $\UU$.
\end{corollary}
\begin{proof}
Uniform relations are closed under Boolean operations and
bounded quantifiers by transitivity of $U$. Each is definable
in $U$ by Theorem~\ref{t:tests}, so collection holds in the
finite expansions. In a positive $\Sigma_1$ formula replace
a bounded universal quantifier followed by an existential
one by collecting the witnesses. For instance,
\[
 \forall z\in b\,\exists w\,\psi(z,w)
 \quad\Longleftrightarrow\quad
 \exists c\,\forall z\in b\,\exists w\in c\,\psi(z,w).
\]
Only the forward direction uses collection. By induction, grouping finitely many witnesses into a tuple
at each step, we obtain a single existential block followed by
a bounded matrix. This proves the first equality. If both
a relation and its complement are existential, their traces
give a two-sided test. By the bijections of Theorem~\ref{t:tests}
its uniform extension is the original relation. This proves
the second equality.

For selection, include the requested output in the witness tuple
and select the whole tuple for its bounded matrix. By
Lemma~\ref{l:persistent} the graph of this tuple-valued function
belongs to $\exists^U\mathfrak R$, hence to $\Sigma_1(\UU)$ by
the first equality. To define the graph of the requested output,
quantify existentially over the selected tuple and read its
output coordinate. This preserves the $\Sigma_1(\UU)$ bound
and also works in the pure $\Sigma_2$ reading. The transitive
closure of the tuple contains that of the output, so the size
bound is preserved as well. Each model can check the bounded requirements using
the specified readings. The selected tuple supplies the witnesses for the original
positive formula. The forcing name certifies the selection
of that tuple.

For parameters in $K$ take a presentation of their tuple in
$D$. If an existential assertion holds in $\UU$, apply
\eqref{eq:lift} and Lemma~\ref{l:restr} to the bounded matrix
of the preceding normal form. We can therefore choose a witness tuple with a presentation in
$D$. This tuple belongs to $K$. Bounded formulas are absolute on
this transitive domain, and the tuple verifies the original
assertion without any use of collection in $K$. Upward
absoluteness gives the converse. Finally, for every $x\in K$
the singleton predicate for $x$ is uniform by the bit reading.
Any $\Sigma_1$-elementary substructure must contain a witness
for its nonemptiness and so must contain $x$.
\end{proof}

%% file: certificates.tex
\needspace{10\baselineskip}
\section{Common certificates for existential statements}\label{s:cert}

Let $F$ be a nonempty lightface $\Sigma^1_3$ set of passing
$T_D$ diagrams. Let $\mathcal A$ be a family of models that
includes the interpretation of each diagram in $F$. The other models need not be given
by diagrams. Write
\[
 I=\bigcap_{X\in\mathcal A}X,\qquad
 W=\bigcap_{X\in\mathcal A}\HC^X,\qquad
 \theta=\min_{X\in\mathcal A}\theta_X .
\]
In particular $\theta<\Omega$. To deduce Theorem~\ref{t:summary} from
Theorem~\ref{t:cert} below, take $\mathcal A$ to consist of
all models and $F$ to consist of all passing $T_D$ diagrams.
These diagrams form a nonempty
$\Pi^1_2$ set by Lemma~\ref{l:supply}. Their minimum height
is the minimum for all models by the same lemma.

We distinguish hereditary countability in $V$ from hereditary
countability in every member of $\mathcal A$.

\subsection{The two intersections}
For the family above, \cite[Theorem~A(3)]{Common} gives
$W=W_\theta$, and \cite[Theorem~B]{Common} gives
$W_\theta\models\ZFC$ since the minimum height is realized.
To compute $I\cap\HC^V$ we must also handle sets that need
only be hereditarily countable in $V$.
\begin{proposition}\label{p:inter}
We have $I\cap\HC^V=W_\Omega$ and $W=W_\theta$.
Moreover $W\models\ZFC$ and $W$ has exactly the reals of $U$.
\end{proposition}
\begin{proof}
By Theorem~\ref{t:U}, $W_\Omega=U\cap\HC^V$. Apply
Proposition~\ref{p:aux} separately to each $X\in\mathcal A$.
This gives $W_\Omega\subseteq I\cap\HC^V$, not yet internal
countability in any particular $X$.
For the converse, take $x\in I\cap\HC^V$ of rank $\xi$.
By induction on rank and the rank segment property,
$x\subseteq W_\xi$. Fix any presentation $z$ of $W_\xi$.
We show that $a_z(x)\in Q(z)$ without assuming that the models
contain $z$ or regard $x$ as hereditarily countable.

We adapt the list argument in the proof of
\cite[Theorem~4.4]{Common}. There the set being presented is
hereditarily countable in every interpretation. Here we need
a bound on the addresses for $x$ that we can read from $z$
alone.

Order the finite descending paths from the root of $z$ by the
Kleene--Brouwer order. This gives a well-order of type $\rho$
greater than the rank of the root, hence greater than $\xi$,
since $W_\xi$ contains all smaller ordinals. For each $b\in F$
take the addresses below $c_\rho$ in rank with supports in
$\rho+\omega$, as in Section~\ref{s:diagrams}. This is a
predecessor-closed copy after taking least representatives;
it contains an address for $x$. Supply the comparison matrix
between these addresses and the nodes of $z$ from the same
section. Its checks are arithmetic, and well-foundedness gives
the actual matrix uniquely. There is no need for $W_\xi$ to
have an address.

For each address, list the real that marks those immediate
members of the root of $z$ that match a member of the address. This is
an arithmetic list in the diagram, the supplied matrix and $z$.
The order on finite paths gives a code for $\rho$ arithmetic
in $z$, so no extra ordinal code is needed as a parameter.
The expanded indices are pairs consisting of $b\in F$ and
a matrix satisfying the arithmetic comparison equations.
They form a nonempty $\Sigma^1_3(z)$ set. Each list contains
$a_z(x)$, although the address of $x$ can vary with the diagram. The list intersection argument
after \eqref{eq:erase} and Proposition~\ref{p:Q} put the marks
in $Q(z)$. Since $z$ was arbitrary, $x\in W_{\xi+1}$.

In a model attaining the minimum, every element of $W$ is
hereditarily countable and hence has rank below $\theta$. The first equality thus puts it in $W_\theta$.
Conversely, each member of $W_\theta$ occurs in some level below
$\theta$ and is internally hereditarily countable throughout
the family by Lemma~\ref{l:tail}. By Lemmas~\ref{l:supply}
and~\ref{l:zf}, $W_\theta\models\ZF$. For $x\in W_\theta$
a well-order of $x$ in $U$ has rank below $\theta$, hence lies
in $W_\theta$. This gives choice. Equality of the real domains
follows by rank.
\end{proof}

In particular these common reals are $Q(\varnothing)$ by
Proposition~\ref{p:inside} and the list argument applied to $F$.
There is no conclusion here that $I=U$.

\needspace{17\baselineskip}
\subsection{A criterion for a fixed witness format}
Fix a parameter-free sentence $\exists y\,R(y)$ in which
$R$ is $\Pi_1$ in the pure language. We regard $y$ as the
\emph{entire} existential block, including any records used
by the test. We may replace a common witness that is hereditarily
countable in $V$ by one with a lightface $\Delta^1_3$ presentation.
We keep $R$ fixed, since an equivalent sentence may call for
different witnesses.

\begin{theorem}\label{t:cert}
Under the family assumption of this section the following
conditions are equivalent.
\begin{enumerate}
\item One parameter-free formula uniquely defines the same
$y$ in each $X\in\mathcal A$, and $X\models R(y)$ in each case.
\item Some $y\in I\cap\HC^V$ satisfies $X\models R(y)$ for
every $X\in\mathcal A$.
\item Some $y\in K$ satisfies $V\models R(y)$.
\item $W\models\exists y\,(y\in\HC\land R(y))$.
\item $U\models\exists y\,(y\in\HC\land R(y))$.
\end{enumerate}
When these conditions hold, a pure $\Sigma_2$ definition in (1)
works in all models of the paper, including those outside
$\mathcal A$.
\end{theorem}
\begin{proof}
To prove that (1) implies (2), take one diagram in $F$. Its unique answer
has empty support by the existential clause. Below $c_0$ its
transitive closure has a countable set of addresses.

To prove that (2) implies (3), use Proposition~\ref{p:inter} to present the
witness on $J$. The condition
\[
                  J(v)\ \land\
                   \forall b\in F\ (Y_b\models R([v]))
\]
is invariant and $\Pi^1_3$. Indeed, if $J(v)$ holds, every $Y_b$
with $b\in F$ contains $[v]$ by Theorem~\ref{t:U} and
Proposition~\ref{p:aux}. A negative answer is witnessed by
the address test and the $\Sigma^1_3$ index condition. By
Lemma~\ref{l:restr} some $v\in D$ satisfies the condition.
Its value $y$ may differ from the original witness, but $R$
still tests the entire original block. Now \emph{the code}
belongs to every model by Lemma~\ref{l:bits}.

Whenever a model $X$ contains a presentation of $y$, we can use
that real parameter to show that $X$ and $V$ agree on $R(y)$. The
low presentation just obtained is available in every $X$. Write failure as $\exists z\,\psi(y,z)$
with bounded $\psi$, using collection for the prenex form if
needed. If a counterexample exists in $V$, then a hereditarily countable
counterexample exists in $V$. To see this, take a countable
elementary substructure of a sufficiently large rank segment,
choosing the substructure to contain a counterexample and every
element of $S_y$. Its collapse fixes $y$. Existence of a
well-founded coded counterexample, with a match to the given
presentation, is $\Sigma^1_2$ in that presentation. Only
well-foundedness is not arithmetic once the structure and match
are supplied. By Shoenfield absoluteness
\cite[Theorem~8F.10(i)]{Mos}, the model then has a code
for some counterexample with this same parameter $y$.
Its collapse witnesses failure there. In the other direction,
a counterexample in the model witnesses failure in $V$ by
bounded absoluteness. Apply this to one diagram in $F$ to obtain (3).
Conversely, read the low code of (3) in all models by
Lemma~\ref{l:bits} and collapse it as in Section~\ref{s:selection}.
Downward absoluteness of $R$ gives (1) with the stated complexity.

Finally, both $W$ and $U$ satisfy choice. Applying the same
countable collapse argument in $W$ for (4) and in $U$ for (5),
we can express each condition by asking whether some presentation
passes the $\Pi^1_2$ test for validity and absence of a coded
counterexample. The test agrees between $W$ and $U$ because they have
the same reals by Proposition~\ref{p:inter}. Between $U$ and
$V$ it agrees by Shoenfield absoluteness
\cite[Theorem~8F.10(i)]{Mos}, since $U$ contains all ordinals. Thus both conditions ask for a
presentation in $Q(\varnothing)$ of an externally true witness.
The test on the presentation is $\Pi^1_2$, so
\eqref{eq:basis} with empty parameter replaces any passing
code in $Q(\varnothing)$ by a passing code in $D$. This gives
(3), possibly with a different witness. Conversely, the code
in (3) already belongs to $D\subseteq Q(\varnothing)$.
\end{proof}

\subsection{Two strict implications}
Consider the full family of models. The following examples
separate existence in each model, existence of a common witness,
and uniform definition of a witness.

\begin{example}[Local witnesses with no common witness]\label{ex:local}
Recall the disjoint tests $L_i$ of Section~\ref{s:diagrams},
now with the empty parameter. In a given model at most countably
many reals $y$ satisfy
\[
                \exists p\in\omega\ \forall n\,L_{y(n)}(p,n).
\]
Choose a real $y$ outside this list. For each $p$, choose an $n$
at which $L_{y(n)}(p,n)$ fails. With $i=y(n)$, the definition of
$L_i$ gives either a counterexample to the original universal
real test or a strategy for the other player avoiding award $i$. Both checks are $\Pi^1_2$. For a counterexample we negate the
$\Sigma^1_2$ matrix, and for a strategy we quantify over plays. By $\DC$ collect the digits, tags and certificates
for all $p$ into a sequence. Let $r$ code $y$ and that sequence.
The resulting test $B(r)$ is $\Pi^1_2$, uniformly without
parameters.

Every model has such an $r$. In $V$ no $r\in D$ passes:
its first component would be in $D$ and hence have one index
successful at every bit. By \eqref{eq:basis} there is no passing
$r$ in $Q(\varnothing)$ either. For a real $r$ shared by
$X$ and $V$, the two agree on $B(r)$ by
\cite[Theorem~8F.10(i)]{Mos}. This excludes a common
\emph{complete} witness, even though the argument in each
model supplies a local one.

To put the example in the stated pure language, require $r$
to be a real and forbid a certificate for $\neg B(r)$.
The latter $\Sigma^1_2$ predicate asks for a real giving a
well-founded recursive-in-the-input tree. Supply that real,
the tree with its computation records, and an ordinal ranking
strictly decreasing at each extension. The checks are bounded
in these sets, with $\omega$ recognized as the least nonzero
limit ordinal and the finite strings checked by closure under
appending digits. Conversely, a well-founded tree has such a
ranking. Quantify universally over these proposed counterexamples
and require $r\subseteq\omega$ for every correct copy of $\omega$.
This gives a pure $\Pi_1$ kernel on $r$ without adding a real
domain to the witness.
\end{example}

\begin{example}[A common witness with no uniform definition]\label{ex:ordinal}
Let $R(\alpha)$ say that $\alpha$ is an ordinal and there is
no injection of $\alpha$ into $\omega$. This is $\Pi_1$.
The single ordinal $\Omega$ belongs to $U$ and works in every
model. For each externally countable ordinal, however, a
diagram interpretation containing a real code for it sees that
it is countable, by Lemma~\ref{l:supply}. Thus condition (2)
of Theorem~\ref{t:cert} fails.

This does not contradict Theorem~\ref{t:main}. For a passing diagram $b$, the interpretation $Y_b$ answers
yes on input $\theta_b$, whereas a model containing a code for $\theta_b$
answers no. The kernel is not uniform on $U$. If all models in a family have the same height, their common
first uncountable ordinal gives a uniform answer. For example, take the
singleton family $\{Y_b\}$. Then (1) and (2) of
Theorem~\ref{t:cert} hold with $\theta_b$, since $\theta_b<\Omega$.
But (3) fails: every ordinal with a real presentation is countable
in $V$. Thus the hypothesis on $F$ cannot simply be dropped.
\end{example}

\needspace{6\baselineskip}
For contrast, allow either $\varnothing$ or a tagged pair
$(1,r)$ with $B(r)$ as in Example~\ref{ex:local}. The test
is uniform on $U$, with only $\varnothing$ successful there,
although each model admits additional answers. The conclusion
of Theorem~\ref{t:main} concerns the new defining formula, not
uniqueness for the test with which one started.

%% file: names.tex
\section{Low presentations of countably many values}\label{s:appendix}

For a fixed real $t$, set $K(t)=\{[v]:v\in D(t),\
v\text{ a presentation}\}$. We prove a version of the naming
result that does not require a common hierarchy. The distinction
we need is between counting presentations and counting the sets
they present.

\begin{proposition}\label{p:cover}
Assume $\ZFC+\Det(\boldsymbol\Sigma^1_2)$. Let $A$ be a
$\Sigma^1_3(t)$ set of presentations with at most countably
many distinct values. Some real in $D(t)$ codes a sequence
of presentations covering all these values. Extra values are
allowed.
\end{proposition}
\begin{proof}
Close $A$ under changing roots and add a presentation of the
empty set. This preserves the complexity; the set of values is
now transitive and still countable. The order types
$\rank([v])+1$ for these presentations have a bounded
$\Sigma^1_3(t)$ set of codes: supply an order with last element
and label the nodes by their ranks, requiring the root at
the last position and each rank to be the supremum of the
successors of the children's ranks. These equations are
arithmetic on the supplied order. By the bounding game in
Lemma~\ref{l:restr} choose $w\in D(t)\cap\WO$ of type strictly
above all the ranks.

Given a list $L$ of presentations with values $x_n$, consider
the set of reals
\[
 R_L=\{\{n:x_n\in y\}: y=[v]\text{ for some }v\in A,\
                                      y\subseteq\{x_n:n<\omega\}\}.
\]
It is countable and $\Sigma^1_3(t,L)$: supply the matrix of
matches between the immediate members of $y$ and the list,
checking that every member occurs and recording all positions,
including repetitions. By the witnessed perfect set game of
Section~\ref{s:common} there is a $\tau\in D(t\oplus L)$
in which every member of $R_L$ is recursive. The relation
\[
      \tau\in D(t\oplus L)\quad\land\quad
                       \forall r\in R_L\ (r\le_T\tau)
\]
on valid lists is $\Pi^1_3$. By \cite[Theorem~6C.5]{Mos},
fix a $\Pi^1_3$ uniformization with $t,L$ as inputs. List the total binary computations relative to the selected
$\tau$, filling invalid positions with the zero real. For each resulting $r$ form a
presentation of $\{x_n:n\in r\}$ by adjoining a root to the
selected copies and identifying repetitions. If $v\in A$ and
$y=[v]$ has all its members on $L$, then the real
$r_y=\{n:x_n\in y\}$ belongs to $R_L$. One of the computations
therefore lists $r_y$, and the corresponding entry presents
$\{x_n:n\in r_y\}=y$. We need this coverage only for values
presented in $A$.

We now show that the \emph{whole} iteration is low.
At a position $i$ of $w$, use as input the preceding lists
combined in columns indexed by their original integer positions
$j<_w i$, filling unused columns with the empty set. Record the
selected $\tau$, the new list and the comparison matrices for
the quotients, using fixed integer codings and zero padding
on inactive positions. Each row is unique given its predecessors:
the graph for $\tau$ is single-valued and the remaining tables
are arithmetic or uniquely determined by the comparison equations.
Checking a history through any specified position is $\Pi^1_3$
in $t,w$ and the history, since checking all the rows adds only
integer quantifiers to the tests for a single row.

\needspace{18\baselineskip}
Induct along the initial segments of $w$. A low history remains
low after appending one row by the restriction on $\tau$ and
the two-sided matrix construction. At a limit, for either value
of a bit of an active row ask whether a history in $D(t)$ through
that row has the indicated bit. This is $\Pi^1_3(t,w)$ by
Lemma~\ref{l:restr}. For each active row the segment ending
at that row is strictly shorter than the limit segment. By
induction it has a history in $D(t)$, and uniqueness forces
all such histories to agree on the bit. The two tests are
therefore complementary. The segment is either all of $w$ or
specified by the integer at the next position. Thus the entire
limit history belongs to $D(t)$, since $w\in D(t)$. This step
does not assume closure under arbitrary countable joins.

Induct on the rank of a value $y$ presented in $A$. Since $A$ is
closed under changing roots, every member of $y$ has already
appeared by the time we reach the position of index $\rank(y)$ in
$w$. The new list
therefore covers $y$. Combine the rows of the final history.
\end{proof}

For reals, with no parameter and with the full family of
models, the following characterization reduces to
\cite[Theorem~4.1]{Spectra}. For arbitrary sets the diagrams
can give different presentations of the same value.

\begin{corollary}\label{c:names}
Under the standing assumptions, let $t$ be fixed and consider
the models containing $t$. A set can be uniquely defined as
the same object in all of them by one formula with parameter
$t$ if and only if it belongs to $K(t)$. A pure $\Sigma_2$
formula suffices. The same holds for any subfamily containing
the interpretations of a nonempty $\Sigma^1_3(t)$ family
of passing $T_D$ diagrams whose interpretations contain $t$.
\end{corollary}
\begin{proof}
By Lemma~\ref{l:bits} we can read a code in $D(t)$ one bit at
a time and then collapse it as in Section~\ref{s:selection}.
Conversely, restrict to the indicated diagrams, which for the full family
are supplied by Lemma~\ref{l:supply}. In each interpretation
$t$ has an address supported in $\omega$. Choose $n<\omega$ larger than every index in this support. In the
table for $n$ the existential clause supplies an address for the
unique output. Its rank is below a later $c_j$ with $j<\omega$,
so it is externally hereditarily countable. The set of all
presentations of these outputs is $\Sigma^1_3(t)$ by the
address test of Section~\ref{s:diagrams}. Apply Proposition~\ref{p:cover} to this set of presentations. Some
entry of the resulting list presents the unique output. Fixing its
integer index gives a presentation in $D(t)$. No rank bound for the output
was imposed in advance.
\end{proof}